\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Prime elements and cubic equations over localisations of nonnormal number fields},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Prime elements and cubic equations over localisations of nonnormal number fields}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let the normal closure of a number field of degree \(d\ge3\)
act as the symmetric group on the embeddings.
We construct one recursive set of rational primes for all
orders in that field such that a plane cubic family counts
the distinct outputs of any program on the localised order.
A condition on a single group element allows us to recover
all prime ideals over a rational denominator from conjugate
products.
We transfer a Fourier estimate for prime elements with
prescribed Frobenius to a system of three linear forms.
The same construction admits a decision algorithm for
quadratic equations over the localised orders of every
number field.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
An integer equation over a number ring must respect the
automorphisms of the ring. Even when there are no nontrivial
automorphisms, inverting one rational prime can introduce
several independent prime ideals. For example a quartic
field with normal closure of group \(S_4\) can have primes
of degrees one and three above the same prime. We will
invert them together and control both valuations.

Koymans and Pagano~\cite{KP22} treat undecidability over
infinite finitely generated rings. Poonen and
Shlapentokh~\cite{PS35} study Diophantine problems for
large subrings of number fields. The bounds of Sun and
Xie~\cite{SX} concern integer unknowns. Here we prescribe
exact counts over rings with infinitely many inverted
primes, allowing the support to be extremely sparse.
Our starting point is the prime element construction
in~\cite{Full56}. Kai's estimates~\cite{Kai88} are used
both for ordinary linear forms and after lifting prime
ideals to intermediate fields.

\begin{figure}[ht]
\centering
\begin{tikzcd}
S_3\arrow[r,"\text{even}"]& A_3\arrow[r,"\text{order three}"]&
\{(123),(132)\}
\end{tikzcd}
\caption{The point stabiliser for a quartic field.
A ray class can select the three even permutations.
Two act transitively on the remaining letters.}
\label{fig:frob90}
\end{figure}
Figure~\ref{fig:frob90} explains the extra step after
Theorem~\ref{th:fields90}. The proportion \(2/3\) for
one element contributes \(8/27\) for the three forms
by the Fourier estimate of Lemma~\ref{lem:fourier90}.
Theorem~\ref{th:single90} gives the result for the
symmetric groups and for the natural alternating groups
of even degree at least four.

\section{A single pairing polynomial for fields of bounded degree}
\label{subsec:cyclopair87}

At a complex embedding the two summands in a power sum can
nearly cancel. We choose the exponent so that the sum has
more cyclotomic factors than there are archimedean places.
One factor then avoids cancellation at every such place.
We use this observation first on each input pair and then
on the difference of the two output powers. The estimates
are elementary and give explicit exponents.

\begin{theorem}\label{th:cyclopair87}
Fix an integer \(n\ge1\). Let \(b\) be odd and positive with
more than \(n\) positive divisors, for instance \(b=3^n\).
Let \(\ell>1\) be odd with all prime factors greater than
\(\max(3,n+1)\). Require
\begin{equation}\label{eq:reserve87}
  \sum_{\substack{j\mid\ell\\j\notin J}}\varphi(j)\ge6b
  \quad\text{whenever }1\in J\subseteq\{j:j\mid\ell\},
                    \quad |J|\le n+1 .
\end{equation}
Take \(A:=2^a>n\) and \(m:=Ab\), with
\[
                 A\ge16\log_2(4b\ell).
\]
For every number field \(K\) of degree at most \(n\), let
\(\mathcal S_K\) consist of the prime ideals \(\mathfrak p\)
not over three for which \(Q:=N\mathfrak p\) satisfies
\begin{equation}\label{eq:psupport87}
        \nu_2(Q-1)\le a,\qquad \gcd(\ell,Q(Q-1))=1.
\end{equation}
The integer polynomial
\[
  F(x,y):=\big((1+3x)^m+(1+3y)^m\big)^\ell+(1+3y)^m
\]
is injective on \(\mathcal O_{K,S}^2\) for every
\(S\subseteq\mathcal S_K\), including infinite subsets.
Here \(\mathcal O_{K,S}\) consists of elements integral
outside \(S\).

The natural density of \(\mathcal S_K\) among prime ideals is
at least
\begin{equation}\label{eq:idealdens87}
                 1-\frac nA-\sum_{q\mid\ell}\frac n{q-1},
\end{equation}
where \(q\) runs over primes. There is also one set of
rational primes, independent of \(K\), of natural density
at least
\begin{equation}\label{eq:ratdens87}
          1-\frac{2n}A-\sum_{q\mid\ell}\frac{n(n+1)}{2(q-1)}
\end{equation}
such that every prime above this set belongs to
\(\mathcal S_K\) in each of the fields. Both lower bounds
can be made arbitrarily close to one.
\end{theorem}

\begin{proof}
Write \(d:=[K:\Q]\), \(V:=S\cup V_\infty\). At a finite
place use the absolute value
\( |t|_{\mathfrak p}:=(N\mathfrak p)^{-\operatorname{ord}_{\mathfrak p}(t)/d}\).
At an infinite place \(w\) take the usual modulus in the
chosen embedding raised to \(\omega_w:=[K_w:\mathbb R]/d\).
Thus \(\sum_{w\mid\infty}\omega_w=1\), and the product
formula gives
\[
          \prod_{w\in V}|t|_w\ge1
                \qquad (0\ne t\in\mathcal O_{K,S}).
\]
In every product below all but finitely many finite factors
equal one, since the elements under consideration are fixed
and nonzero.

Suppose two pairs have the same image. For \(i=1,2\) put
\[
    u_i:=1+3x_i,\qquad v_i:=1+3y_i,\qquad
    W_i:=u_i^m+v_i^m .
\]
All \(u_i,v_i\) are nonzero since they are one modulo three
at every prime over three. A root of \(Z^m=-1\) has order
divisible by \(2^{a+1}\), so its degree is at least
\(2^a>n\). Thus both \(W_i\) are nonzero. Also \(K\)
contains no nontrivial \(\ell\)-th root of unity, since
\(q-1>n\) for every prime \(q\mid\ell\).

If \(W_1^\ell=W_2^\ell\), it follows that \(W_1=W_2\), then
\(v_1^m=v_2^m\) and \(u_1^m=u_2^m\). Both ratios are roots
of unity congruent to one modulo \(3\mathcal O_K\), by
integrality of the roots of unity and the congruences at all
primes over three. For a nontrivial such root \(\xi\), the
absolute norm of \(1-\xi\) would be at least \(3^d\) and at
most \(2^d\). Thus the pairs coincide. This also handles
\(3\mid m\), without any separability assumption modulo three.

Assume henceforth that
\begin{equation}\label{eq:collision87}
            0\ne W_1^\ell-W_2^\ell=v_2^m-v_1^m.
\end{equation}
Write
\[
 \begin{aligned}
   h_{iw}&:=\max(|u_i|_w,|v_i|_w),&
          H_i&:=\prod_{w\in V}h_{iw},\\
   h_w&:=\max(h_{1w},h_{2w}),& H&:=\prod_{w\in V}h_w,\\
   M_w&:=\max(|W_1|_w,|W_2|_w),& M&:=\prod_{w\in V}M_w .
 \end{aligned}
\]
These products are at least one. Moreover \(v_2-v_1\)
is a nonzero element of \(3\mathcal O_{K,S}\). The product
formula and the triangle inequality give
\begin{equation}\label{eq:lowerpair87}
                3\le\prod_{w\in V}|v_2-v_1|_w\le2H .
\end{equation}
For \(h_w=h_{iw}\) we have \(M_w\ge |W_i|_w\). The other
pair, indexed by \(i'\), satisfies
\(|W_{i'}|_w\le c_w h_{i'w}^m\) with \(c_w=1\) at finite
places and \(c_w=2^{\omega_w}\) otherwise. Hence
\[
 \frac{M_w}{h_w^m}
 \ \ge\ \frac{|W_1 W_2|_w}{c_w(h_{1w}h_{2w})^m}.
\]
Taking products gives
\begin{equation}\label{eq:combinepair87}
                   H^m\le 2M(H_1 H_2)^m.
\end{equation}

We next bound \(H_i\) for each \(i\). Write
\(\Phi_j(X,Y):=Y^{\varphi(j)}\Phi_j(X/Y)\) for the
homogeneous cyclotomic polynomial. We have
\[
            W_i=\prod_{j\mid b}\Phi_{2j}(u_i^A,v_i^A).
\]
At each infinite place choose a root of \(Z^b=-1\) nearest
to the quotient of the smaller of \(u_i^A,v_i^A\) in modulus
by the larger, with arbitrary choices in ties. There are
more available orders \(2j\) than places. Fix one order
\(2j\) never chosen for this pair, put \(e:=\varphi(2j)\)
and \(C_i:=\Phi_{2j}(u_i^A,v_i^A)\).
Distinct roots have distance at least
\(2\sin(\pi/b)\ge4/b\), so the quotient is at distance at
least \(2/b\) from every root of order \(2j\). Inversion
preserves the order of a root. Factoring the larger entry
out of each linear form therefore gives
\[
          |C_i|_w\ge b^{-e\omega_w} h_{iw}^{Ae}
                        \qquad(w\mid\infty).
\]

At an odd prime in \(S\), normalise the two entries
\(u_i,v_i\) by dividing by the one of larger absolute value.
Their \(m\)-th powers cannot sum to zero in the residue
field. Indeed a solution would give an element of order
divisible by \(2^{a+1}\), contrary to \eqref{eq:psupport87}.
Every homogeneous factor then has unit value after this
normalisation.
At a dyadic prime let \(e_0:=\operatorname{ord}_{\mathfrak p}2\).
If the normalised sum vanishes in the residue field, the
normalised quotient \(t\) satisfies \(t^b\equiv1\bmod\mathfrak p\)
since the \(A\)-th power is a field automorphism there.
Repeated squaring gives
\[
       \operatorname{ord}_{\mathfrak p}(t^{Ab}-1)
          \ge\min(A,e_0+1)=e_0+1.
\]
Indeed a positive order \(j_0\) of \(z-1\) increases to at
least \(\min(2j_0,j_0+e_0)\) for \(z^2-1\), and
\(A>n\ge e_0\). Thus \(t^{Ab}+1\) has order exactly \(e_0\).
Every normalised factor is integral, so each has order at
most \(e_0\). The dyadic loss over all places is at most
a factor of two. Since \(W_i/C_i\) is a nonzero \(S\)-integer,
we conclude that
\[
 M\ge\prod_{w\in V}|W_i|_w\ge\prod_{w\in V}|C_i|_w
       \ge \frac{H_i^{Ae}}{2b^e},
       \qquad H_i^A\le 2bM .
\]
Combining this with \eqref{eq:combinepair87} gives
\begin{equation}\label{eq:innerpair87}
              H^A\le(2M)^{1/b}(2bM)^2\le8b^2M^3 .
\end{equation}

Finally, at each infinite place choose an \(\ell\)-th
root of unity nearest to the quotient of the smaller of
\(W_1,W_2\) in modulus by the larger. Let \(J\) consist of
the orders chosen, together with one. Set
\[
  R:=\sum_{\substack{j\mid\ell\\j\notin J}}\varphi(j),
  \qquad
  C:=\prod_{\substack{j\mid\ell\\j\notin J}}\Phi_j(W_1,W_2).
\]
The same distance estimate gives
\(|C|_w\ge\ell^{-R\omega_w} M_w^R\) at infinity. At finite
places in \(S\) the absolute value is exactly \(M_w^R\).
Indeed the only possible residue root of \(Z^\ell=1\) is
one, and it is simple by \eqref{eq:psupport87}. Its factor
has already been omitted from \(C\). The complementary
product is a nonzero \(S\)-integer by \eqref{eq:collision87}.
Consequently
\[
        (M/\ell)^R
       \le\prod_{w\in V}|W_1^\ell-W_2^\ell|_w
       \le 2H^m .
\]
Using \eqref{eq:innerpair87} and \(R\ge6b\) gives
\[
        H^{A/2}\le H^{A-3m/R}
           \le 8b^2\ell^3\,2^{3/R}
           \le(4b\ell)^3 .
\]
Thus \(H\le2^{3/8}<3/2\), contradicting
\eqref{eq:lowerpair87}. The proof uses the actual
coordinates, so no finiteness or effectivity assertion
about points of bounded projective height is needed.

For the density assertions we use the Chebotarev density
theorem in its natural density form, for instance
\href{https://aareyanmanzoor.github.io/assets/articles/lagarias-odlyzko.pdf}
{Lagarias and Odlyzko, \emph{Effective Versions of the
Chebotarev Density Theorem}, (1.1)}.
Up to finitely many primes, \(Q\equiv1\bmod t\) means
complete splitting in \(K(\zeta_t)/K\), of degree at least
\(\varphi(t)/n\). Taking \(t=2^{a+1}\) and the distinct
primes dividing \(\ell\) gives \eqref{eq:idealdens87}.
The set has a natural density by applying the same theorem
to the compositum.

For the common rational set omit the primes dividing
\(6\ell\) and all primes \(p\) with
\(p^f\equiv1\bmod t\) for some such \(t\) and \(1\le f\le n\).
Every residue degree is at most \(n\). Modulo a prime \(q\)
dividing \(\ell\), at most \(\sum_{f=1}^n f=n(n+1)/2\)
unit classes are lost. Modulo \(2^{a+1}\) the order is a
power of two and hence divides \(2^{\lfloor\log_2 n\rfloor}\)
if it is at most \(n\). The unit group is the product of a
group of order two and a cyclic group, so at most \(2n\)
classes are lost. Prime densities in arithmetic progressions
give \eqref{eq:ratdens87}.

To realise the hypotheses, choose a prime
\(q>\max(6b+1,n+1)\) and put \(\ell=q^{n+1}\).
At least one positive power of \(q\) is missing from \(J\),
contributing at least \(q-1\) to the sum in
\eqref{eq:reserve87}. The product of \(n+1\) distinct primes
above the same bound also works. All these primes can be
taken arbitrarily large and outside any prescribed finite
set. Then \(a\) can be taken arbitrarily large. This proves
both assertions on approximation to density one.
\end{proof}

For example, take \(n=2\), \(b=9\), \(\ell=59^3=205379\),
and \(A=512\). The three nontrivial divisors of \(\ell\)
have totients at least \(58>54\), and \(4b\ell<2^{23}\).
Thus the same polynomial with \(m=4608\) works in all
quadratic fields. The common rational support has density
at least \(1-4/512-3/58>0.94\).

\section[Height at bounded prime support]{A height bound with a bounded number of prime divisors}
\label{sec:smallrad36}

We need a uniform estimate while the primes in a unit equation
vary. The number of primes can be held fixed during each search.
R.~Zhang~\cite{ZRad36} gives a stronger result without this
restriction. H.~Pasten~\cite[Theorem 1.1]{Pasten36} gives a
quantitative improvement. We include a proof of just the special
case needed here. It uses Zhang's interpolation by finite
differences and Pasten's weighted evaluation set, determinant
and congruence corrections~\cite[Lemmas 2.1, 3.1 and \S5]{Pasten36}.
We keep the interpolation dimension fixed, so a fixed number
of boxes suffices for all the rounding errors. This avoids any
estimate for a product of valuations. A finite trigonometric
polynomial will suffice to choose the interpolation prime.

\begin{lemma}\label{lem:rad36}
Fix \(s\ge1\) and \(\varepsilon>0\). For coprime positive
integers \(a,b\) put \(c=a+b\), \(R=\operatorname{rad}(abc)\)
and \(H=\log c\). If \(\omega(abc)\le s\), then
\[
                         H<R^\varepsilon
\]
for all sufficiently large \(R\), uniformly in the primes.
Consequently \(H\le X^{o(1)}\) uniformly when
\(\omega(abc)\le s\) and all primes of \(abc\) are at most \(X\).
In particular the absolute values of the prime exponents in
rational solutions of \(u+v=1\) supported on any such set of
at most \(s\) primes are bounded by \(X^{o(1)}\).
\end{lemma}

\begin{proof}
Take \(0<\varepsilon\le1\) and fix an integer
\(m>3000/\varepsilon\). We first establish the interpolation
estimate with this fixed \(m\). Multi-indices are nonnegative,
\(|y|=\sum_i y_i\), and \(w^y=\prod_i w_i^{y_i}\), with
\(0\le i<m\).

\paragraph{An evaluation set.}
For a prime \(q\) and integers \(v_i\equiv i\bmod m\),
\(|v_i|\le mq/2\), set
\[
 D=(m+1)q,\qquad K=(m+2)q,\qquad
 V=\{(x,y)\in\Z\times\mathbb N^m:
          |y|\le K,\ 0\le mqx+v\cdot y<K\}.
\]
Write \(\mathcal V\) for \(V\) together with its translate
by one in the \(x\)-direction. Give \(x\) weight \(q\) and
each \(y_i\) weight one. Evaluation on \(V\) is injective on
rational polynomials of weight less than \(D\).

Indeed, suppose such a nonzero polynomial \(P\) vanishes on \(V\).
On the larger set given by \(y\ge0,\ mqx+v\cdot y\ge0\),
its values have bounded denominators and some value is nonzero,
by first varying \(x\) and then the \(y_i\).
Scale \(P\) so these values are integral and at least one
is prime to \(q\). On \(\F_q[u,T_0,\ldots,T_{m-1}]\) define
a linear functional by sending \(u^jT^y\) to zero unless
\(j\equiv v\cdot y\bmod mq\), in which case use
\[
                 P((j-v\cdot y)/(mq),y)\bmod q .
\]
This functional is nonzero. For nonnegative \(a_i\equiv v_i\bmod mq\)
consider the ideal
\[
 I=(u^m-1,\ u^{a_i}T_i-1\ (0\le i<m)).
\]
Multiplication of a monomial by \(u^{mq}-1\) gives a
first difference in \(x\) under the functional. Each factor
\(u^{a_i}T_i-1\) gives a difference shifting \(y_i\) by one
and \(x\) by \((a_i-v_i)/(mq)\). These operations preserve
the support congruence and lower polynomial weight by at
least \(q\) and one, respectively, before reduction.
Since \((u^m-1)^q=u^{mq}-1\), any product of \(K\)
generators has enough such differences to annihilate \(P\),
even after leaving at most \(q-1\) factors of \(u^m-1\)
unpaired with a full block. Thus the functional kills \(I^K\).

With subscripts read cyclically, the same ideal is generated by
\(T_0-1\) and the \(uT_i-T_{i-1}\). Both presentations
impose \(u^m=1\) and \(T_i=u^{m-i}\) and follow from them.
The \(T_i\) therefore span the quotient by \(I\).
Reducing coefficients successively modulo \(I\) shows that
modulo \(I^K\) it suffices to take one \(T_i\) times fewer than
\(K\) of the latter generators. Every monomial so obtained
has \(j<K\) and \(|y|\le K\). Whenever the support congruence
holds it evaluates at a point of \(V\). This would make
the functional zero, proving injectivity.

\paragraph{The determinant estimate.}
Call a rational number a \(Q\)-unit if its numerator and
denominator are prime to the integer \(Q\ge2\). Suppose
\(z,w_i\) are \(Q\)-units with \(z\ne1\) and
\[
 z\equiv1\bmod Q^q,\qquad
 \rho_i w_i\equiv\rho_*\bmod Q ,
\]
where the \(\rho_i,\rho_*\) are positive integer \(Q\)-units
at most \(\exp(t)\), with \(0\le t\le\log Q\).
Let \(h\) be the logarithm of the largest absolute entry
of the primitive integral vector proportional to
\((z^x w^y)_{(x,y)\in\mathcal V}\). We claim that
\begin{equation}\label{eq:radheight36}
              \frac{\log Q-t}{2}
                \le \frac hD+\frac{t}{m+1}+O_m(1).
\end{equation}
Write \(n=x+\lceil K/2\rceil\), so \(0\le n=O(D)\)
on \(\mathcal V\). The primitive entries are
\(b_{x,y}=\gamma z^n w^y\) for a single \(Q\)-unit
\(\gamma\), by primitivity. With columns indexed by \(\mathcal V\) and
multi-index binomials denoting products, take integral rows
\[
 \begin{aligned}
 A_{r,\nu}&=\binom nr\binom y\nu
                 &&(qr+|\nu|<D),\\
 B_\beta&=b_{x,y}\binom y\beta
                 \rho_*^{K-|y|}\rho^{y-\beta}
                 &&(|\beta|<D/2).
 \end{aligned}
\]
In the second row set an entry to zero unless \(y\ge\beta\).
Put \(f_i=\rho_iw_i/\rho_*\). A rational relation would give
\(P(x,y)+z^n f^y G(y)=0\), with \(P\) of weight less than
\(D\) and \(G\) of degree less than \(D/2\). Subtracting
\(z\) times this equation from its translate in \(x\) shows
that \(P(x+1,y)-zP(x,y)\) vanishes on \(V\). It is identically
zero, so comparison of top weights gives \(P=0\), and then
\(G=0\) by injectivity. The binomial bases in the two rows
imply independence.

Take a nonzero square minor using all rows. By the binomial
theorem each \(B_\beta\) is a sum of rows
\[
  \gamma\rho_*^{K-|\beta|}w^\beta
  \binom{\nu}{\beta}(z-1)^r(f-1)^{\nu-\beta} A_{r,\nu}
                 \qquad(r\ge0,\ \nu\ge\beta)
\]
where we extend the formula for \(A_{r,\nu}\) to all weights.
The sum truncates on the finite column set. Subtract the terms
of weight less than \(D\), using coefficients with denominators
prime to \(Q\). The remaining row is divisible by \(Q^{D-|\beta|}\)
in this localisation. Thus the original integral determinant
is divisible by \(Q^{\sum_\beta(D-|\beta|)}\).

There are \(\asymp_m D^m\) rows of the second kind and
\(O_m(D^m)\) of the first, since \(r\le m\) there.
The entries of the first kind are at most \(\exp(O(D))\),
and those of the second at most
\(2^K\exp(h+(K-|\beta|)t)\) in absolute value.
The determinant expansion, with \(N_1\) the number of second
rows, gives
\[
 \sum_\beta (D-|\beta|)(\log Q-t)
       \le N_1(h+qt)+O_m(DN_1).
\]
Here the logarithm of the factorial of the matrix size is
\(O_m(N_1\log D)\). This proves~\eqref{eq:radheight36}.

\paragraph{Congruences from a large triple.}
We allow any upper bound \(W\ge\log R\) to handle small
radicals at the same time. Suppose that along a sequence
with \(W\to\infty\) we have \(H\ge\exp(\varepsilon W)\).
Arrange \(a\le b\), let \(\alpha_k\) run through the at most
\(s\) primes of \(ab\), and write
\[
 z=-a/b=-\alpha^{e},\qquad A=\max_k|e_k|,\qquad
 (H-\log2)/W\le A\le H/\log2 .
\]
The lower bound follows from \(b\ge c/2\).
Set
\[
 d=\lfloor H/(2W)\rfloor,\quad
 Q_0=\prod_{p\mid c}p^{\lfloor v_p(c)/d\rfloor},\quad
 G=\min\{(\log A)/4,(\log Q_0)/2\}.
\]
Then \(Q_0^d\mid c\), and
\(H-dW\le d\log Q_0\le H\), hence \(W\le\log Q_0\le3W\)
for large \(W\). In particular \(G\ge\varepsilon W/8\).

For \(1\le j<\sqrt A\) round the components of \(je/A\)
to form an integral vector \(b(j)\). Partition the error
vectors \(b(j)-je/A\) into \(O_{m,s}(1)\) boxes of side
at most \(1/m\). Group the pairs
\[
                (j,\rho),\qquad 1\le\rho\le Q_0\exp(-G),
\]
by box and by the residue of \(\rho\alpha^{b(j)}\) modulo
\(Q_0\). One group has
\(N\gg_{m,s}\sqrt A\exp(-G)\ge c_{m,s}A^{1/4}\) members
for some \(c_{m,s}>0\). Its \(j\)'s are distinct, since for
fixed \(j\) the allowed \(\rho\)'s are distinct modulo \(Q_0\).
Their gcd with \(Q_0\) is the same for all \(\rho\), as
\(\alpha^{b(j)}\) is a unit there. Divide all corrections
\(\rho\) and \(Q_0\) by this common gcd, calling the new modulus
\(Q\) and keeping \(\rho\) for the new corrections. We now have
\[
 Q^d\mid c,\qquad 1\le\rho\le Q\exp(-G)=\exp(t),\qquad
 \rho\alpha^{b(j)}\ \text{constant and invertible modulo }Q .
\]

\paragraph{Choosing \(q\).}
Let \(J\) denote the selected set of \(j\)'s. We need a prime
\(d/4<q\le d\) for which the classes \(qj/A\) meet every open
arc of radius \(\xi=1/(4m)\) in \(\mathbb R/\Z\).
Here is a direct second moment argument. For fixed \(h\ge1\) put
\(S_h(r)=\sum_{j\in J}\exp(2\pi\mathrm i hrj/A)\).
Orthogonality over a period and periodicity give
\[
        \sum_{1\le r\le d}|S_h(r)|^2\le (A+d)hN ,
\]
since each \(j\) has at most \(h\) matches modulo \(A\)
after multiplication by \(h\).
Fix an integer \(L>1/\xi^2\). Except for
\(O_m((A+d)/N)\) integers \(r\le d\), all
\(|S_h(r)|<N/(4L)\) for \(1\le h<L\). For these good \(r\)
and every real \(\theta\), expansion of the square gives
\[
 \frac1N\sum_{j\in J}
 \frac1L\left|\sum_{h=0}^{L-1}
       \exp(2\pi\mathrm i h(rj/A-\theta))\right|^2
                    >\frac12 .
\]
Outside the indicated arc about \(\theta\), the individual
normalised squares are at most \(1/(4L\xi^2)\), by the
geometric sum formula. Thus no such arc is empty.

There are \(\gg d/\log d\) primes in \((d/4,d]\).
For completeness, writing \(\vartheta(n)=\sum_{p\le n}\log p\),
the primes between \(\lceil n/2\rceil\) and \(n\), excluding the
lower endpoint, divide \(\binom n{\lfloor n/2\rfloor}\).
Iteration gives \(\vartheta(n)\le2n\log2+O(\log n)\).
The same binomial is at least \(2^n/(n+1)\), and its valuation
at \(p\) is at most \(\lfloor\log n/\log p\rfloor\) by the
factorial formula. Hence
\(\vartheta(n)\ge n\log2-O(\sqrt n\log n)\) upon removing
higher prime powers. The asserted count follows by subtraction.
The exceptional integers are \(o(d/\log d)\), since
\(A/d=O(W)\), \(\log d=O(\log A)\) and
\(W=O_\varepsilon(\log A)\). The required prime therefore exists.

\paragraph{Final height comparison.}
Fix one selected pair \((j_*,\rho_*)\). For \(0\le i<m\)
choose a selected pair \((j_i,\rho_i)\) with
\(q(j_i-j_*)/A\) within \(\xi\) of \(i/m\) modulo one.
Set \(\lambda_i=(j_i-j_*)/A\) and
\(w_i=\alpha^{b(j_i)-b(j_*)}\).
We can choose \(v_i\equiv i\bmod m\) with
\[
           |\lambda_i-v_i/(mq)|\le1/(4mq).
\]
Since \(|\lambda_i|\le A^{-1/2}\), we have \(|v_i|\le mq/2\)
eventually. The selected congruences give
\(\rho_iw_i\equiv\rho_*\bmod Q\), and \(z-1=-c/b\)
is divisible by \(Q^q\) since \(q\le d\).

On \(\mathcal V\) the range of \(x+\lambda\cdot y\)
has length at most \(1+K/(mq)+K/(2mq)\le4\).
The exponent of \(\alpha_k\) in \(|z^xw^y|\) equals
\[
       e_k(x+\lambda\cdot y)+
           \sum_i y_i\big(b_k(j_i)-b_k(j_*)-\lambda_i e_k\big).
\]
The summands in parentheses are bounded in modulus by \(1/m\)
by the common box. Thus the range of this exponent has
length at most \(4|e_k|+2K/m\).
Subtracting each minimum exponent gives primitive integral
coordinates up to signs. Consequently
\[
               h\le4\log(ab)+2KW/m\le8H+2KW/m .
\]
Since \(H/q\le12W\) eventually, \(K/D\le2\) and
\(t\le3W\), inequality~\eqref{eq:radheight36} now yields
\[
 \varepsilon W/16\le G/2
      \le 103W/m+O_m(1).
\]
This contradicts the choice of \(m\).

Taking \(W=\log R\) gives the first assertion. Taking
\(W=s\log X\ge\log R\) and allowing arbitrarily small
\(\varepsilon>0\) gives the second, even for bounded \(R\).
Clearing denominators in \(u+v=1\),
removing the common factor and rearranging signs gives such
a coprime triple. Every prime exponent of \(u,v\) is bounded
in absolute value by \((\log c)/\log2\).
\end{proof}

For an actual computation on a given finite support one may
instead use the explicit bound of Gy\H ory and Yu~\cite[Theorem 1]{GY36}.
This separates the finite test from the asymptotic estimate.

\subsection{A height estimate for finitely many translates}

We use the interpolation method of Zhang and
Pasten~\cite{ZRad36,Pasten36} in the form proved in
Section~\ref{sec:smallrad36}. For a more general number field
claim see also T.~Tanaka's preprint
\href{https://hexagonmath.org/pdf/2612.02221v1}{\emph{An
Unconditional Sub-Exponential \(abc\) Inequality over Arbitrary
Algebraic Number Fields}}. The argument here needs neither
that claim nor a linear \(abc\) inequality.

\begin{lemma}\label{lem:heights88}
Fix \(K\) of degree \(d\), a finite set of at least \(d+1\)
distinct elements \(a\) of \(K\), and \(s\). Suppose all \(x-a\)
are nonzero and their finite divisors together are supported
above at most \(s\) rational primes at most \(X\). Then
the absolute logarithmic height of \(x\in K\) is at most
\(X^{o(1)}\), uniformly in these primes.
\end{lemma}

\begin{proof}
Use the absolute values of Theorem~\ref{th:cyclopair87},
normalised for the product formula. For a nonzero integral
ideal \(\mathfrak a\) write
\(L(\mathfrak a)=d^{-1}\log N\mathfrak a\).
Suppose along a sequence with \(W=\log X\to\infty\) that
\(H=h(x)\ge\exp(\epsilon W)\) for some \(\epsilon>0\).

At each archimedean embedding at most one of the shifts
can satisfy
\(
 |\sigma(x-a)|<c\max(1,|\sigma x|)
\)
for a sufficiently small fixed \(c>0\).
Indeed outside a fixed disc all the distances are large,
and inside it use the minimum spacing. Choose \(a\) avoiding
every such exception and choose a second shift \(a'\ne a\).
Put \(z_0=(x-a')/(a-a')\). Thus \(h(z_0)=H+O(1)\), and
\(1-z_0\) has finite positive valuation mass
\[
 \sum_{\mathfrak p}
       \max(0,\operatorname{ord}_{\mathfrak p}(1-z_0))
                          L(\mathfrak p)=H+O(1).
\]
This follows by computing the height of \(1/(1-z_0)\),
whose archimedean contribution is bounded. Allow also the
fixed primes in the shift differences.

Let \(h_K\) be the class number and \(\mu\) the number of
roots of unity in \(K\). Put \(z=z_0^{h_K\mu}\).
For each prime ideal in the divisor of \(z_0\) choose a
generator of \(\mathfrak p^{h_K}\) whose archimedean log
coordinates are \(O_K(1+L(\mathfrak p))\). This follows
by subtracting the weighted mean and reducing modulo the lattice
of ordinary units in the product formula hyperplane.
Together with fundamental units these give a list \(\alpha\)
of bounded length such that
\[
 z=\alpha^e,\qquad
 \sum_i h(\alpha_i)\ll W,\qquad
 \sum_i |e_i|h(\alpha_i)\ll H,\qquad
 H/W\ll A:=\max_i|e_i|\ll H .
\]
Indeed the contribution from the finite places satisfies
\[
 \sum |\operatorname{ord}_{\mathfrak p}(z_0)|L(\mathfrak p)
 \le 2h(z_0).
\] The remaining unit in the expression for
\(z_0^{h_K}\) has height \(O(H)\), so its coordinates in
the fixed unit lattice are \(O(H)\).
Raising to \(\mu\) removes the torsion. The lower bound
for \(A\) follows from \(h(z)=h_K\mu h(z_0)\).

Let \(C\ge1\) be fixed so large that the sum of
\(L(\mathfrak p)\) over the positive divisor of \(1-z_0\)
is at most \(CW\). Write
\[
 D_0=\lfloor H/(3CW)\rfloor,\qquad
 \mathfrak q_0=
   \prod_{\operatorname{ord}_{\mathfrak p}(1-z_0)>0}
   \mathfrak p^{\lfloor\operatorname{ord}_{\mathfrak p}(1-z_0)/D_0\rfloor}.
\]
Then \(L(\mathfrak q_0)\asymp W\) by the mass estimate
and rounding. All the \(\alpha_i\) are units at
\(\mathfrak q_0\) and \(z\equiv1\bmod\mathfrak q_0^{D_0}\).
The constants in these comparisons are independent of the
interpolation dimension \(m\) below.

Fix \(m\ge3\). For integers \(1\le j<\sqrt A\) round
\(je/A\) to an integral vector \(b(j)\). Group the errors
by boxes of side \(1/m\). Put
\[
 G=\min\{(\log A)/(4d),L(\mathfrak q_0)/2\}\gg_\epsilon W .
\]
For every \(j\) use all nonzero algebraic integers \(\rho\)
with every archimedean modulus at most
\(\exp(L(\mathfrak q_0)-G)\). By lattice counting there are
\(\gg_K N\mathfrak q_0\exp(-dG)\) choices. For fixed \(j\)
their products \(\rho\alpha^{b(j)}\) are distinct modulo
\(\mathfrak q_0\), by the norm bound on a difference.
Grouping also by this residue gives one box and residue
with a set \(J\) of \(\gg_m A^{1/4}\) distinct indices.

All the corrections in this group have the same ideal
\(\mathfrak g=(\rho,\mathfrak q_0)\).
Set \(\mathfrak q=\mathfrak q_0/\mathfrak g\).
Choose an integral ideal \(\mathfrak b\) of bounded norm
in the class of \(\mathfrak g\), coprime to \(\mathfrak q_0\).
Indeed one may fix in each class more pairwise coprime
representatives than the bounded number of primes in
\(\mathfrak q_0\), by ideal approximation.
Choose \(\gamma\) with \((\gamma)\mathfrak g=\mathfrak b\)
and every archimedean modulus
\(\ll_K\exp(-L(\mathfrak g))\), again by balancing with units.
After multiplying each correction by \(\gamma\), they are
integral, units at \(\mathfrak q\), and their products
with \(\alpha^{b(j)}\) agree modulo \(\mathfrak q\).
Their archimedean moduli are bounded by \(\exp(t)\) with
\[
             0\le t\le L(\mathfrak q)-G+O(1).
\]
In particular \(L(\mathfrak q)\gg_\epsilon W\).

Use the prime selection argument in the proof of
Lemma~\ref{lem:rad36} with \(D_0\) in place of its upper
endpoint \(d\). Indeed \(A/D_0=O(W)\),
\(\log D_0=O(\log A)\) and \(W=O_\epsilon(\log A)\), so
the same second moment excludes \(o(D_0/\log D_0)\) integers.
There is a prime \(D_0/4<q\le D_0\) such that the classes
\(qj/A\), \(j\in J\), meet every open arc of radius \(1/(4m)\).
Fix \(j_*\in J\). As there, choose \(j_i\in J\), \(0\le i<m\),
and put
\[
  \lambda_i=(j_i-j_*)/A,\qquad
  w_i=\alpha^{b(j_i)-b(j_*)},\qquad
  |\lambda_i-v_i/(mq)|\le1/(4mq),\qquad v_i\equiv i\bmod m.
\]
Here \(|v_i|\le mq/2\) for large \(X\).
Writing \(\rho_i,\rho_*\) for the corrected integers gives
\(\rho_i w_i\equiv\rho_*\bmod\mathfrak q\).

For clarity, the determinant estimate \eqref{eq:radheight36}
over \(K\) in this notation reads
\[
       \frac{L(\mathfrak q)-t}{2}
            \le \frac{h_*}{D}+\frac{t}{m+1}+O_m(1).
\]
Here \(D=(m+1)q,\ B=(m+2)q\), and \(h_*\) is the logarithmic
projective height of
\((z^u w^y)_{(u,y)\in\mathcal V}\) for the same evaluation
set with bound \(B\). To see this, use the rows of that proof
with \(b_{u,y}=z^{u+\lceil B/2\rceil}w^y\), without making
the vector primitive. The injectivity of rational evaluation
persists over \(K\) by rank, and row independence uses only
\(z\ne1\). At the primes of \(\mathfrak q\) the binomial row
subtraction gives divisibility by
\(\mathfrak q^{\sum_\beta(D-|\beta|)}\) with local unit
denominators. There the local maximum of the \(b_{u,y}\)
is one. At every other finite place the determinant is bounded
by this local maximum raised to the number of second rows.
At infinity use the same row estimates with the local
maximum, the bound \(\exp(t)\) on each correction, and
the normalised archimedean weights. The product formula for
the nonzero minor now gives precisely the displayed estimate.

On \(\mathcal V\) the range of \(u+\lambda\cdot y\) has
length at most four. Hence the exponent of each \(\alpha_i\)
has range of length at most \(4|e_i|+2B/m\) by the common
error box. Translating each exponent interval to start at
zero only rescales the projective vector. Therefore
\[
       h_*\le\sum_i(4|e_i|+2B/m)h(\alpha_i)
             \ll H+BW/m .
\]
Since \(H/q\ll W\), the determinant estimate gives
\(G/2\le C'W/m+O_m(1)\) with \(C'\) independent of \(m\).
Choosing \(m\) sufficiently large and then letting \(X\)
grow gives the required contradiction.
\end{proof}

\section[Two witnesses without rational denominators]{Two witnesses with no new denominators in proper subfields}
\label{sec:units88}

We now change which primes we invert. At a rational prime
we use just one prime ideal of residue degree one. This
allows the variable selecting a computation to range over
the whole number field. In particular it need no longer be
rational. We use Kai's theorem on prime elements in linear
patterns~\cite[Theorem 1.1]{Kai88}.

\begin{definition}\label{def:thin88}
For a number field \(K\) and a set \(S\) of nonzero prime
ideals put
\[
 B_S=\{u\in K:\operatorname{ord}_{\mathfrak p}u\ge0
                           \text{ for every }\mathfrak p\notin S\}.
\]
A program takes its arguments in \(K\) as tuples of rational
coordinates in an integral basis. Write \(W_i(\mathbf t)\)
for the set of distinct natural numbers it prints.
\end{definition}

\begin{theorem}\label{th:units88}
For every number field \(K\) and every computable nondecreasing
unbounded \(b:\mathbb N\to\mathbb N\) there is an infinite
recursive set \(S\) of principal prime ideals of degree one
over distinct unramified rational primes, with
\[
  \#\{\mathfrak p\in S:N\mathfrak p\le X\}\le b(\lfloor X\rfloor)
   \quad(X\ge1),\qquad
  \sum_{\mathfrak p\in S}(N\mathfrak p)^{-\epsilon}<\infty
                       \quad(\epsilon>0).
\]
Write \(B=B_S\). Then \(B\cap L=\mathcal O_L\) for every
proper subfield \(L\) of \(K\). For \(k\ge2\) there is
one integer polynomial \(P_k(c,Z_1,\ldots,Z_{k-1},V)\)
of degree \(2k\) in the witnesses and linear in \(V\).
For every program \(i\) and arity \(r\ge1\) one can compute an
integer polynomial \(J_{i,r}\) such that for all
\(\mathbf t\in B^r\),
\begin{equation}\label{eq:count88}
 \#\{(\mathbf Z,V)\in B^k:
         P_k(J_{i,r}(\mathbf t),\mathbf Z,V)=0\}
                 =\#W_i(\mathbf t).
\end{equation}
The polynomials may be chosen independently of \(b\).
Each fibre at \(c\in B\) is smooth, geometrically integral and rational,
and admits no nonconstant morphism from the affine line over
an algebraic closure. Every infinite subset of its \(B\)-points
is Zariski dense.
\end{theorem}

\begin{example}\label{ex:units88}
Let \(K=\Q(\mathrm i)\), with \(\mathrm i^2=-1\).
The factorisation \(13=(3+2\mathrm i)(3-2\mathrm i)\)
illustrates the choice at a split prime. Inverting the first
factor gives \((3-2\mathrm i)/13\), but \(1/13\) has
valuation \(-1\) at the other factor. The example illustrates
the valuation argument only. The construction will start
above a much larger cutoff. On its ring \(B\), the program
accepting just \(a+b\mathrm i\) with \(a,b\in\Z\) and
\(b=2a\) can print \(0,1,1\) on acceptance. The quartic
then has two solutions at \(3+6\mathrm i\) and none at
\(3-6\mathrm i\), although its coefficients are integers.
Conjugation does not preserve \(B\).
\end{example}

\subsection{Two unit conditions}

The role of the next lemma is to keep the witness degree
independent of \([K:\Q]\). With many translates we could use
Lemma~\ref{lem:heights88} directly. With just two, an
archimedean estimate replaces the choice of a translate.

\begin{lemma}\label{lem:twounits88}
Fix \(K\), \(0\ne\Delta\in\Z\) and \(s\). If \(u,u+\Delta\)
are nonzero and their finite divisors are supported above at
most \(s\) rational primes at most \(X\), then
\(h(u)\le X^{o(1)}\) uniformly, for the absolute logarithmic
height.
\end{lemma}
\begin{proof}
Suppose \(H=h(u)\ge X^\epsilon\) along a sequence, and
put \(W=\log X,\ z_0=-u/\Delta\). As in the generator
construction of Lemma~\ref{lem:heights88},
\(z_0^{h_K\mu}\) is a product of a bounded number of
algebraic numbers of heights \(O(W)\) with integer
exponents \(O(H)\). Here \(h_K\) is the class number
and \(\mu\) is the number of roots of unity in \(K\).
The fixed prime divisors of \(\Delta\) are harmless.
At any embedding \(\sigma\), if \(|1-\sigma z_0|<1/2\),
apply Matveev's complex logarithm bound
\cite[Corollary 2.3]{Matveev88} to the logarithm of the
product. Use principal logarithms of the factors and add
an integer multiple of \(\log(-1)=\mathrm i\pi\) to take
the principal argument, with coefficient \(O(H)\).
The form is nonzero since \(h(z_0)=H+O(1)\).
The bound gives
\[
     \log^+ |1-\sigma z_0|^{-1}
                 \ll W^{O(1)}\log(2H)=o(H).
\]
Indeed sufficiently close to one the resulting logarithm
has modulus \(O_K(|1-\sigma z_0|)\), and outside that
neighbourhood the assertion is immediate.
Computing the height of \(1/(1-z_0)\) therefore gives
\[
 \sum_{\mathfrak p}\max(0,\operatorname{ord}_{\mathfrak p}
                (1-z_0))L(\mathfrak p)=H+o(H),
 \qquad L(\mathfrak p)=[K:\Q]^{-1}\log N\mathfrak p .
\]
The support of \(1-z_0\) also has bounded size.
From the choice of \(D_0=\lfloor H/(3CW)\rfloor\)
onwards the proof of Lemma~\ref{lem:heights88} now applies
verbatim. The rounded ideal still has logarithmic norm
between constant multiples of \(W\), since the change
in the mass divided by \(D_0\) is \(o(W)\). This gives the
same contradiction.
\end{proof}

\paragraph{Choice of residue classes.}
Write \(d=[K:\Q]\). Use Theorem~\ref{th:cyclopair87}
with \(n=d\) and outer exponent \(\ell\) a sufficiently
high power of one prime \(l>\max(3,d+1)\). This meets
\eqref{eq:reserve87} by leaving at least one sufficiently
large divisor after the allowed deletions.
Take its inner exponent parameter \(a\) at least
\(2+v_2(d)\). Choose distinct primes \(q\ge5\) and
\(\beta\equiv1\bmod4\) away from \(2,3,l\) and the
discriminant of \(K\). Put
\[
   \Delta=2^{a+1}3lq\beta,\qquad
   D>d(d+1),\qquad D\equiv0\bmod\#(\mathcal O_K/\Delta)^\times .
\]
In particular \(D\) is even. Choose a unit class
\(\gamma\bmod\Delta\mathcal O_K\) equal to \(5\) modulo
\(2^{a+1}\), a rational primitive root modulo \(l\), and
one modulo \(3q\). At \(\beta\) give it nonsquare norm.
This is possible by surjectivity of each finite field norm
in the unramified product. For a generator in this class
of positive field norm a rational prime \(p\), we have
\[
 v_2(p-1)=2+v_2(d),\qquad p\not\equiv0,1\bmod l,
 \qquad \left(\frac{-\beta}{p}\right)=-1 .
\]
The first assertion follows from \(p\equiv5^d\bmod 2^{a+1}\)
by successive squaring. The last follows by reciprocity since
\(p\equiv1\bmod4\). Thus the pairing theorem applies to
all the prime ideals we shall use. Require their norms to
exceed \(10+\Delta+d\), and exclude ramification.

\paragraph{The polynomial.}
Fix \(m=k-1\) and take nonzero integer weights \(c_j\) of
absolute value at most two and sum one. For odd \(m\)
use \(1\) followed by pairs \(1,-1\), and for even \(m\)
use \(2,-1\) followed by such pairs.
Choose an even \(M>2m+2\).
The positive labels \(L_j=L(k,j)\) are injective, computable
with a decidable range and computable inverse. Start them
above the orders at one fixed prime over \(q\) of all nonzero
\(u-1\) with \(u,u+\Delta\in\mathcal O_K^\times\).
This finite list is effective by the two-term unit equation
bound~\cite[Theorem 1]{GY36}, after allowing the primes of
\(\Delta\).
For \(t\in B\) put
\begin{align*}
 C(t)&=(1+\Delta)^2 q^M(1+2qt)^D,\\
 H(t)&=\prod_{j=1}^{d+1}(1+\beta j^2 C(t)^2),\\
 x_j&=1+\Delta H(t) q^{L_j}(1+qZ_j),\qquad
 w=\sum_{j=1}^m c_jx_j .
\end{align*}
Set
\begin{equation}\label{eq:primegraph88}
    P_k(t,\mathbf Z,V)=
       V\big(1+C(t)(w-1)\big)
                     \prod_{j=1}^m x_j(x_j+\Delta)-1 .
\end{equation}
No factor of \(H(t)\) vanishes, since \(-\beta\) has odd
valuation at every prime over \(\beta\), and \(C(t)\ne0\)
by integrality at \(q\).
For every solution, all factors multiplied by \(V\) are
units. At every prime over \(q\),
\(\operatorname{ord}(x_j-1)=1+L_j\), since \(q\) is
unramified and \(H(t)\equiv1\bmod q\). Thus an entry
determines its position and \(k\). The map \(t\mapsto C(t)\)
is injective on \(B\). Equal values give a root of unity
as the ratio of the two factors \(1+2qt\). It is one
modulo \(q\mathcal O_K\), hence one by the norm bound
\(2^d<q^d\) for the difference from one.

\paragraph{Bounding all possible arguments.}
Write \(\mathcal H(y)=\exp h(y)\). For each \(\mathfrak p\)
in the support, \(1+\beta j^2 C^2\) has order
\(2\min(0,\operatorname{ord}_{\mathfrak p} C)\).
This uses the nonsquare condition and the cutoff on \(p\).
At each archimedean embedding, for all but at most one
\(j\in\{1,\ldots,d+1\}\),
\[
 |1+\beta j^2(\sigma C)^2|\ge c_0\max(1,|\sigma C|)^2
\]
with an effective \(c_0>0\). Indeed on the unit disc subtract
two such expressions after division by the respective \(j^2\),
and outside it use \(\beta|\sigma C|^2-1\).
Choose a single \(j\) good at every embedding.
For \(y\in B\setminus\{0\}\) put
\(N^+(y)=\prod_{\mathfrak p}
 (N\mathfrak p)^{\max(0,\operatorname{ord}_{\mathfrak p}y)}\).
By the product formula, the norm of the positive divisor
of this good factor, all of it outside \(S\), is at least
\(c_0^d\mathcal H(C)^{2d}\).
For a solution the factor divides every \(x_i-1\) outside
\(S\). The elementary height inequalities for a power and
an invertible affine map therefore give
\begin{equation}\label{eq:heightunits88}
      \mathcal H(t)^{2dD}\ll N^+(x_i-1).
\end{equation}
The constant depends effectively on \(K,k\) and the fixed
choices. The bound holds even if more permitted primes
are subsequently inverted.

For finite support \(T\), list all \(u\) with
\(u,u+\Delta\in B_T^\times\) by the same unit equation
bound as before. The value \(u=1\) is impossible by the
cutoff on \(1+\Delta\). The labels give a finite list
of possible tuples across \emph{all} \(k\), and
\eqref{eq:heightunits88} gives a finite computable list of
arguments for each. Indeed the number of elements of \(K\)
of height \(\mathcal H\le Y\), \(Y\ge1\), is \(O_d(Y^{d(d+1)})\).
Their primitive minimal polynomials have degree at most \(d\)
and coefficient sizes at most \(2^d Y^d\) by the product
formula for the height in terms of conjugates and the leading
coefficient. Round the bounds outwards and list all roots in
\(K\). The entries and argument determine the witnesses by
division. Their finite divisors decide ring membership.
Thus for tuples using only old entries there is a finite
list of primes outside which adjoining new primes cannot
supply any new solution.

\subsection{Adding one solution}

Fix a finite support \(T\) already constructed and \(t\in B_T\).
The chosen generators of the primes have class \(\gamma\)
and are positive at all real embeddings.
Write \(C(t)=a_0/d_0\) in coprime integral elements by taking
\(d_0\) to be the product of those generators raised to the
denominator orders. The orders are multiples of \(D\),
since the fixed factors of \(C\) and \(2q\) are prime to \(T\).
Thus \(d_0\equiv1\bmod\Delta\), and \(d_0,a_0\)
are positive at real embeddings.
In \(m+1\) variables over \(\mathcal O_K\) seek prime
elements on the forms
\begin{equation}\label{eq:formsunits88}
 Q,\quad A_i,\quad A_i+\Delta Q\quad(1\le i\le m),\quad
   d_0Q+a_0\left(\sum_i c_i A_i-Q\right).
\end{equation}
Require \(Q\equiv\gamma\bmod\Delta\) and, outside \(T\),
\[
 A_i\equiv(1+\Delta H(t) q^{L_i})Q
           \pmod{\Delta H(t)q^{L_i+1}} .
\]
Require \(Q\) to be a unit at all the prescribed primes.
Every form has class \(\gamma\) modulo \(\Delta\).

At prescribed primes outside \(\Delta\), \(A_i\equiv Q\)
and \(1+\Delta\) is a unit, since \(H(t)\equiv1\) at any
prime dividing \(1+\Delta\). Thus all forms are local units.
At unprescribed primes away from \(d_0(1+\Delta)\) take
\(Q=A_i=1\). At primes dividing \(1+\Delta\), the last
form reduces to \(d_0Q\) and the \(A_i\) can avoid \(0,1\)
with \(Q=1\), as these primes are odd. At a prime dividing
\(d_0\) take \(Q=1\) and all \(A_i=1+v\), choosing \(v\)
outside \(0,-1,-1-\Delta\). The last form reduces to
\(a_0v\). This proves local admissibility.

The forms are pairwise nonproportional. When \(m=1\)
the last root in \(A_1/Q\) is \(1-1/C(t)\), of order
\(-M\) above \(q\). For \(m>1\) all the \(A_i\) occur in
that form. Choose a fixed small convex box in the space
of integral basis coordinates about \(Q=1,A_i=2\), so all
forms at every embedding have modulus bounded away from
zero and at real places are positive. Dilate by \(X\).
Impose the required congruences by one lattice coset in
each variable, fixing a permissible unit value of \(Q\)
locally. Kai's Theorem 12.1 and Remark 12.3~\cite{Kai88}
give, with \(u=d(m+1)\),
\begin{equation}\label{eq:countprimes88}
             \gg X^u/(\log X)^{2m+2}
\end{equation}
tuples with distinct rational prime norms.
Indeed the coset substitution is invertible over \(\Q\)
in lattice coordinates. On the kernel of one linear part
another has full rational rank \(d\) by independence over
\(K\). The local factors are positive by the checks above
and the Chinese remainder theorem. The norm of each value
is comparable with \(X^d\). Among prime ideal powers, values
whose norm is a proper prime power cost \(O(X^{d/2}\log X)\)
possibilities for a single form. There are at most \(d\)
prime ideals over a rational prime, and only boundedly many
associates per ideal in the box since their quotients are
units bounded in all embeddings. Each value fixes one
variable given the others. Equal norms cost \(O(X^{u-1})\)
by the polynomial grid bound, since on the kernel of one
form the other can be nonzero. These losses remain negligible
with logarithmic weights.

\paragraph{Identities forced by the new units.}
In the ratios \(z_i=A_i/Q\) write
\[
                Y=1+C(t)\left(\sum_i c_i z_i-1\right).
\]
Suppose two rational functions \(U,U+\Delta\) are both
products of integer powers of \(z_i,z_i+\Delta,Y\) times
\(T\)-units. Then either both are constant or
\begin{equation}\label{eq:rigidunits88}
                   U=z_i\quad\text{or}\quad U=-\Delta-z_i.
\end{equation}
Here is a direct proof. Write \(U=P/R,\ U+\Delta=P'/R\)
using a common product of the pole factors, with
the factors normalised as displayed. The three products
are pairwise coprime, and \(P'-P=\Delta R\).
In the nonconstant case their maximum degree \(e\)
is at most \(2m+1\). Restrict to a general affine line,
which preserves degrees and avoids simultaneous zeros.
The three fibres over \(0,-\Delta,\infty\) together have at
most \(2m+2\) points including infinity, and at least
\(e+2\) by Riemann--Hurwitz.

Compare the top degree \(e\) terms at a prime over \(q\),
using the minimum order of the coefficients of each form.
The first two orders when present are \(M\) times the
respective exponents of \(Y\), by multiplicativity of the
Gauss valuation. The third is one modulo \(M\). The minimum
must occur twice, so both \(P,P'\) have degree \(e\)
and equal exponents of \(Y\), necessarily zero.
Modulo that prime they are equal monomials up to their
unit coefficients. Thus each active coordinate occurs
in both with equal exponent \(v>0\), using opposite shifts.
No such coordinate occurs in \(R\).

Specialise one active coordinate to the root of its factor
in \(P\). When \(m>1\), every factor of \(R\) remains
nonconstant and coprime to every remaining factor of \(P'\).
For \(Y\) this follows from the number of remaining variables,
or from the negative order of its remaining root above \(q\)
if just one remains. Hence \(R=1\) and there is no other
active coordinate. When \(m=1\), \(R\) is a power of \(Y\),
which is a unit above \(q\) at the chosen endpoint.
In both cases the order comparison there gives \(v=1\).
In the latter case, \(Y\) vanishes modulo every prime above
two at the endpoint, as \(C(t)\equiv1\bmod2\) and both
endpoints are even. Dividing the specialised identity by
\(\Delta\) shows \(R\) is a unit there, so again \(R=1\).
The two affine possibilities are exactly \eqref{eq:rigidunits88}.

\paragraph{Excluding unintended solutions.}
Adjoin the prime ideals of the forms, obtaining \(T'\).
Every \(T'\)-unit is a \(T\)-unit times a product of integer
powers of the new elements, since their ideals are distinct
primes. By Lemma~\ref{lem:twounits88} the possible entries
\(U,U+\Delta\in B_{T'}^\times\) have logarithmic height
\(X^{o(1)}\). Their exponents at the new primes have
absolute value \(X^{o(1)}\). Removing the corresponding
powers of elements of height \(O(\log X)\) leaves \(T\)-units
of height \(X^{o(1)}\). There are \(X^{o(1)}\) such units
since the old generators are fixed and the logarithmic
embedding modulo torsion is a lattice.

For each choice substitute the forms for the new elements
in the relation between the two units. If this is not an
identity, clearing denominators excludes \(O(X^{u-1+o(1)})\)
tuples in total by the grid bound. Indeed the degrees and
number of polynomials are \(X^{o(1)}\), and passing from
\(K\)-variables to integral basis coordinates preserves
nonzero polynomials by dominance. In an identity the two
homogeneity degrees are zero by simultaneous rescaling.
Divide by the appropriate powers of \(Q\) and absorb
\(d_0\) into the \(T\)-units. A constant uses no new factors
by unique factorisation. Otherwise \eqref{eq:rigidunits88}
applies, and \(-\Delta-z_i\) reduces to \(-1\) above \(q\),
so it cannot be used as an entry. Thus the only possible
new entries are the \(z_i\). They are new because of the
prime denominator \(Q\), and have the intended labels.

By \eqref{eq:heightunits88} and the finite list argument,
choosing the new norms large enough excludes changes using
only old entries. Any new solution must therefore use the
current \(k\), with \(z_i\) in a nonempty set \(I\) of
positions and fixed old entries \(\xi_i\) in the others.
For a possible new argument \(t'\) we have
\[
 \mathcal H(t')^{2dD}\ll N^+(z_i-1)
       \le |N_{K/\Q}(A_i-Q)|\ll X^d \qquad(i\in I).
\]
There are \(O(X^\delta)\) possibilities, with
\(\delta=d(d+1)/(2D)<1\). This bound lists elements of
the fixed field before specifying the new primes. Keep
only those integral above \(2q\).
The remaining test is that
\[
  1+C(t')\left(\sum_{i\in I} c_i A_i/Q+
                          \sum_{i\notin I} c_i\xi_i-1\right)
\]
be a \(T'\)-unit. Its logarithmic height is \(O(\log X)\).
As above this leaves only \((1+\log X)^{O(1)}\) unit
expressions per candidate. Nonidentities cost
\(O(X^{u-1+\delta}(1+\log X)^{O(1)})\) points in total.

In an identity the numerator after multiplication by \(Q\)
is proportional to one of the prime forms. It involves an
active coordinate, and in the singleton case its root in
that coordinate has order \(-M\) above \(q\), since all old
entries are integral there. Thus it must match the last form
of \eqref{eq:formsunits88}. This forces all coordinates active.
Setting all \(A_i=Q\) fixes the scalar, and comparison gives
\(C(t')=C(t)\), hence \(t'=t\). Conversely the required
solution exists. The congruences give \(Z_i\) outside \(T'\)
integrally, and the product defining \(V^{-1}\) is a unit.
A prescribed finite list of nonzero polynomials in the
ratios can also be avoided at cost \(O(X^{u-1})\). All
losses are smaller than \eqref{eq:countprimes88} for large \(X\).

\begin{proof}[Proof of Theorem~\ref{th:units88}]
Use the pairing polynomial of Theorem~\ref{th:cyclopair87}
in a fixed binary tree and pair the result with an ordinary
integer code for \((i,r)\). This gives \(J_{i,r}\) with
disjoint injective images on the eventual ring. At every
stage enumerate requests over the current finite localisation
by dovetailing the programs on its tuples, including all
\(k\ge2\). For each distinct output request one solution at
\(t=J_{i,r}(\mathbf t)\) for that \(k\). Suppress duplicates,
and serve the first waiting request if any. This schedule
uses no oracle for the final support. Each tuple uses finitely
many denominators. Use the first stage-many programs,
tuples in a fixed enumeration of \(K\), values of \(k\)
and computation steps, testing membership in the current ring.

There are no solutions at the start by the label choice.
For each request search for a block as above by enumerating
integral tuples, checking the congruences, prime ideals,
signs and avoidance, and comparing the complete finite
solution lists before and after adjoining the block.
The exclusions prove termination, without an effective error
term for the prime asymptotic. Require the new norms to
exceed all old ones, the stage number, \(2^{j^2}\) and a
cutoff at which \(b\) reaches \(j\), where \(j\) is the
total size after the block. This proves recursiveness and
both sparsity bounds. The support is infinite since some
program prints infinitely many distinct numbers. Every
eventual solution occurs at a finite stage. This proves
\eqref{eq:count88}.

At fixed input the \(x_i\) are invertible affine coordinates.
The equation is a graph over the complement of the \(2m+1\)
hyperplanes, so is smooth, geometrically integral and rational
of degree \(2m+2\). Each \(x_i\) is a unit, hence constant on
any affine line mapping into the graph. At stage \(n\)
avoid in the new ratios the first \(n\) nonzero polynomials
in \(m\) variables over \(K\) in a fixed enumeration.
Since the ratios on the new solution are precisely its
\(x_i\), any proper closed subset of a fixed fibre contains
only finitely many of its ring points. For coefficients
over an algebraic closure take a product of conjugates.

Finally suppose \(\mathfrak p\in S\) lies over
\(\mathfrak l\) in a proper subfield \(L\).
Its relative ramification index and residue degree are one.
Since \([K:L]>1\), another prime of \(K\) lies over
\(\mathfrak l\). That prime is not inverted, so an element
of \(B\cap L\) has nonnegative order at \(\mathfrak l\).
All other primes of \(L\) give the same integrality
immediately.
\end{proof}

\begin{corollary}\label{cor:units88}
On \(B\) all computably enumerable predicates have
single-fold definitions by quartics in two witnesses.
This witness count is optimal in general. A finite system
of polynomial equations over \(B\) can be replaced by a
single integer polynomial with two witnesses preserving
its solution count at every input. The same representations
exist with three witnesses of total witness degree six and
four of total witness degree eight.
\end{corollary}
\begin{proof}
Print zero once on acceptance. For a system enumerate
solutions in the recursive ring, printing a distinct natural
number for each tuple. For the lower bound, factor a
univariate polynomial over \(K\) and test its roots in
\(B\), handling the zero polynomial separately. Thus one
witness cannot represent the halting set on ordinary
integer inputs.
\end{proof}

For \(K\ne\Q\) this gives equations with integer coefficients
and integer inputs on a ring having no extra rational numbers.
It does not give witnesses in \(\Z\). Indeed for ordinary
integer inputs any solution of \eqref{eq:primegraph88} over
\(\mathcal O_K\) would give an entry with both translates
ordinary units, contrary to the starting labels. More
generally for inputs in a proper subfield the witnesses
together with the inputs must generate \(K\), by the
intersection assertion and the same argument.

\begin{example}\label{ex:prime88}
To see the four prime forms directly, use small illustrative
constants \(\Delta=10,\ q=5,\ C=25,\ H=1,\ L_1=1\) and \(m=1\)
in the algebraic identities. These are not the full parameter
choices of the theorem. In the Gaussian integers put
\[
 Q=3+2\mathrm i,\quad R=2-\mathrm i,\quad
 A=Q+50(Q+5R)=653-148\mathrm i .
\]
The norms of \(Q,A,A+10Q,Q+25(A-Q)\) are respectively
\(13,448313,482873,278207513\), all prime.
On inverting these four elements take
\[
 Z=R/Q,\qquad x=A/Q,\qquad
 V=\frac{Q^3}{A(A+10Q)(Q+25(A-Q))}.
\]
Then \(x=1+50(1+5Z)\) and \(Vx(x+10)(1+25(x-1))=1\).
The reductions of \(\mathrm i\) at the four primes are
\(5,396822,471561,7942428\), respectively. At the other
prime above each norm the corresponding element is a unit.
The script \path{verification88/units88.py} checks these
claims and the nonsquare calculation for \(9861\) triples
\((p,j,c)\) with \(7\le p<350,\ p\equiv1\bmod4\),
\((\frac{-5}{p})=-1,\ 1\le j\le3\) and \(c\bmod p\).
\end{example}

\section[Counting on plane cubics]{Prescribing solution counts on a plane cubic}
\label{sec:cubic88}

We can remove the third linear factor from the quartic in
two witnesses. We vary the distance between the two remaining
zeros and impose a congruence at a high power of that distance.
The quotient of the two units detects an unwanted point even
when their common scale has changed.

\begin{theorem}\label{th:cubic88}
For every number field \(K\) the conclusions of
Theorem~\ref{th:units88} for \(k=2\) hold with witness
degree three on a separately constructed support.
In particular the ring \(B\) is recursive, satisfies
\(B\cap L=\mathcal O_L\) for every proper subfield \(L\)
and admits single-fold definitions of all computably
enumerable predicates by one integer equation in two
witnesses, linear in the second. Every fibre at a ring
input is isomorphic over \(K\) to the projective line
with three rational points removed.
\end{theorem}

\subsection{The distance and the ratio}

Retain the residue conditions of Section~\ref{sec:units88}.
Write \(d=[K:\Q]\). With the prime \(\beta\) chosen there
let
\[
 G(X)=\prod_{j=1}^{d+1}(1+\beta j^2 X^2),\qquad
 g(t)=G(1+qt),\qquad f(t)=\Delta g(t)^{3D}.
\]
Choose the unramified prime \(q\) after \(\beta\) and
outside the prime divisors of \(6l\beta G(1)G'(1)\).
We may increase the power of two in \(\Delta\), extending
the class of the prime generators by the same scalar \(5\)
at two. This preserves the conditions for pairing. Use the
larger cutoff on the inverted primes as well.
Here \(D\) is chosen after the final choice of \(\Delta\)
and is a multiple of the exponent of
\((\mathcal O_K/\Delta\mathcal O_K)^\times\).
At primes above \(q\), \((G(X)-G(Y))/(X-Y)\) takes unit
values when \(X,Y\equiv1\bmod q\), by its value at \((1,1)\).
Thus \(g\) is injective on \(B_S\). If \(f(t')=f(t)\),
then \(g(t')/g(t)\) is a root of unity congruent to one
modulo \(q\) at every place over \(q\), hence one by the
norm bound. Thus \(f\) is injective too. For any \(t,t'\)
in this ring \(f(t')/f(t)\equiv1\bmod q\) locally there.

Define
\[
         M(t)=d^{-1}\log N^+(f(t)).
\]
For every permitted support \(S\), finite or infinite,
\(f(t)\ne0\), and no prime of \(S\) has positive order on it.
Indeed at such a prime each factor of \(g\) has order
\(2\min(0,\operatorname{ord}_{\mathfrak p}(1+qt))\).
The good-factor estimate preceding \eqref{eq:heightunits88}
applies with \(C=1+qt\). Every factor has nonnegative
order outside \(S\). We obtain
\[
 M(t)\ge\log\Delta+3D(\log c_0+2h(1+qt)),
 \qquad h(f(t))\le C_1 M(t)
\]
where the first estimate can also be used with the
parenthesis replaced by its positive part, since
\(N^+(g(t))\ge1\). In particular \(M(t)\ge1+6h(t)\)
by choosing \(\log\Delta\ge1+6\log(2q)-3\log c_0\)
with \(c_0\le1\), using \(h(1+qt)\ge h(t)-\log(2q)\)
and \(D\ge1\). This gives the second estimate with
effective \(C_1\).

For an integer \(b_0>2C_1+14\) put
\begin{equation}\label{eq:cubic88}
 x=1+f(t)^{b_0}(1+qZ),\qquad
 y=x+f(t),\qquad P(t,Z,V)=Vxy-1.
\end{equation}
At any solution \(x,y\) are units and \(x\ne1\).
Writing \(z=y/x\), the height of \(x-1\) is at least
\(b_0 M(t)\) by divisibility outside \(S\). As
\(x=f(t)/(z-1)\), we have
\begin{equation}\label{eq:large88}
 h(z)\ge (b_0-C_1) M(t)-2\log2> 10 M(t).
\end{equation}
On the other hand the positive divisor of \(z-1\) outside
\(S\) is exactly that of \(f(t)\). With absolute values
normalised as before this gives
\begin{equation}\label{eq:mass88}
 h(1-z)=M(t)+
       \sum_{v\in S\cup V_\infty}\log^+ |1-z|_v^{-1}.
\end{equation}

For a fixed finite \(T\) and \(z\in B_T^\times\setminus\{1\}\),
the sum in \eqref{eq:mass88} over \(T\cup V_\infty\) is
at most \(C_T\log(2+h(z))\) with effective \(C_T\).
This is the logarithmic forms bound of Evertse and Gy\H ory
as stated in \cite[Proposition 5]{Gyory88}, with \(\alpha=1\)
and fixed generators of the unit group modulo torsion.
A finite unit group is immediate. Consequently the entire
list of \((t,Z,V)\) over \(B_T\) is finite and computable.
Indeed \eqref{eq:large88}--\eqref{eq:mass88} bound \(h(z)\)
effectively since \(h(1-z)\ge h(z)-\log2\). Then \(h(t)\)
is bounded, and the two elements determine both witnesses.
The bound for \(h(z)\) is independent of \(b_0>C_1+14\).
For the empty support increase \(b_0\) so that
\eqref{eq:large88}, using \(M(t)\ge1\), excludes that
entire bounded range.

\begin{lemma}\label{lem:ratio88}
When the size of the finite support stays bounded and
its prime norms are at most \(X^{O(1)}\), all solutions
have \(h(z),h(t),h(x),h(y)\le X^{o(1)}\).
\end{lemma}
\begin{proof}
Suppose \(H=h(z)\ge X^\epsilon\) along a sequence.
The archimedean contribution in \eqref{eq:mass88} is
\(o(H)\), by the same logarithmic forms argument as
in Lemma~\ref{lem:twounits88}. The bases have heights
\(O(\log X)\) because \(z\) is a unit on a bounded number
of primes. The finite mass in \eqref{eq:mass88} on the
support alone is therefore between \(H/2\) and \(2H\).
Use the determinant argument of Lemma~\ref{lem:heights88}
with \(z_0=z\), using only this part of the positive divisor
of \(1-z\) to form \(\mathfrak q_0\). More explicitly,
if the sum of the \(L(\mathfrak p)\) on the support is
at most \(C\log X\), use \(D_0=\lfloor H/(6C\log X)\rfloor\).
Rounding loses at most \(C\log X\) in \(L(\mathfrak q_0)\),
which remains comparable to \(\log X\).
The bases for \(z_0^{h_K\mu}\) are units there, and the
remaining determinant proof only uses the resulting
congruence, the bounded number of primes in this ideal
and the generator bounds for \(z_0\). No control on
the number of primes of \(1-z_0\) off the support is
needed. The same contradiction bounds \(h(z)\).
Now use \eqref{eq:large88} and \(x=f(t)/(z-1)\).
\end{proof}

\subsection{A sieve for the quotient}

Fix an old finite support \(T\) and a desired input \(t\in B_T\).
Write \(f(t)=a_0/d_0\) in coprime integral elements by using
the old generators for the denominator, as in
\eqref{eq:formsunits88}. Thus \(d_0\equiv1\bmod\Delta\)
by the exponent \(3D\), \(a_0\equiv0\bmod\Delta\), and both
elements are positive at every real embedding. Seek prime
values of
\begin{equation}\label{eq:triple88}
                   Q,\quad A,\quad d_0 A+a_0 Q
\end{equation}
with \(Q\equiv\gamma\bmod\Delta\), and away from \(T\)
impose
\[
     A\equiv(1+f(t)^{b_0})Q\bmod q f(t)^{b_0},
\]
taking \(Q\) a local unit at these prescribed primes.
All forms have class \(\gamma\). At a prescribed prime
\(A\equiv Q\), \(a_0\equiv0\) and \(d_0\) is a unit.
At a prime dividing \(d_0\) take \(A=Q=1\). Elsewhere
take \(Q=1\) and avoid the two forbidden values of \(A\),
possible since all dyadic primes were prescribed.
The preceding prime count therefore gives
\(\gg X^{2d}/(\log X)^3\) tuples with distinct prime norms
of size comparable to \(X^d\).
Let \(T'\) adjoin their prime ideals. The intended solution
has
\[
              x_0=A/Q,\qquad z_0=1+f(t)Q/A .
\]
The congruences supply \(Z\) and \(x_0,x_0+f(t)\) are units.

Consider a solution at some \(t'\in B_{T'}\) and denote
its first unit by \(x'\) and its quotient by \(z'\).
Lemma~\ref{lem:ratio88} and the fixed unit lattice, exactly
as in Section~\ref{sec:units88}, leave \(X^{o(1)}\)
possibilities for multiplicative expressions \(\mathcal X,\mathcal Z\)
specialising to \(x',z'\). They are products of integer powers
of the three forms times old units. Their absolute exponents
and the logarithmic heights of their scalar factors are
\(X^{o(1)}\). A necessary condition is
\begin{equation}\label{eq:power88}
             \mathcal X(\mathcal Z-1)/\Delta
                         \ \text{specialises to a cube in }K .
\end{equation}
The following argument gives uniformity as the powers vary.

\begin{lemma}\label{lem:sievecubic88}
Except on \(O(X^{2d-1/5+o(1)})\) tuples in total,
\eqref{eq:power88} with \(\mathcal Z\) nonconstant requires
that \(\mathcal Z\) be a fractional linear function of
\(s=A/Q\) taking \(0,-f(t),\infty\) bijectively onto
\(0,1,\infty\).
\end{lemma}
\begin{proof}
Write \(\mathcal Z=cQ^n s^a(s+f(t))^b\), with \(c\ne0\).
Use rational primes \(p\) between \(X^{1/5}\) and \(2X^{1/5}\)
splitting completely in the normal closure of \(K(\sqrt{-3})\).
By Chebotarev there are \(\gg X^{1/5}/\log X\).
At each take one place of residue field \(\F_p\). Discard
fixed bad primes and primes where a nonzero scalar in
the two expressions fails to be a unit. These cost
\(X^{o(1)}\) primes by their heights. All nonzero exponents
and their nonzero sums occurring below have absolute value
less than \(p\) for large \(X\).

If \(n\ne0\), fix any \(s\ne0,-f(t)\) modulo \(p\).
As a function of \(Q\), \(\mathcal Z-1\) has simple
zeros away from zero and infinity over the algebraic closure.
The factor \(\mathcal X\) has neither zeros nor poles there.
If \(n=0\), vary \(s\) for each \(Q\ne0\). As a function
of \(s\), \(\mathcal Z\) has zeros and poles only in
\(\{0,-f(t),\infty\}\). If the entire inverse image of one
is also in this set, its degree is one by Riemann--Hurwitz
applied to the three fibres. The degree is determined by
\(a,b,-a-b\) and is unchanged on reduction. When it is
one the remaining endpoint must map to one. Unless that
identity holds in \(K\), discard the primes where it holds
on reduction, again at cost \(X^{o(1)}\) by the height
of the difference from one. Thus outside the stated
alternative there is a zero of \(\mathcal Z-1\) off
the three endpoints. Its multiplicity is one or two
since the logarithmic derivative is
\[
                     \frac a s+\frac b{s+f(t)}
\]
with nonzero numerator of degree at most one over the
common denominator. Here too \(\mathcal X\) is a unit
at that zero.

In either case the function in \eqref{eq:power88} has
a zero of multiplicity prime to three. The smooth
projective model of its cube root is geometrically
integral of genus \(X^{o(1)}\), by tame Riemann--Hurwitz
since the degree of the function is \(X^{o(1)}\).
By Hasse--Weil it has at most \(p+1+X^{o(1)}\sqrt p\)
points. Since \(p\equiv1\bmod3\), each nonzero cube
value contributes three points. Indeed off the zeros and
poles the cover is finite \'etale and hence already normal.
Including zeros, poles
and exceptional endpoints among the allowed residues
still leaves at most half of all residue pairs for large
\(X\). A global cube reduces to a cube whenever the
expression is defined with nonzero reduction.

In the \(2d\) integral basis coordinates reduction to each
residue pair is surjective with equal fibres. For a box of
side comparable with \(X\) containing the original region,
let \(I_p\) indicate a forbidden residue and \(\mu_p\ge1/2\)
its proportion modulo \(p\). Average over integer points
in the box. For \(p\ne p'\), the Chinese remainder theorem
and counting residue classes in intervals give
\[
  \mathbb E (I_p-\mu_p)(I_{p'}-\mu_{p'})
                           =O_d(pp'/X).
\]
With \(J\) usable primes the second moment of the sum
of the centred indicators is \(O(J+J^2 X^{-3/5})\).
On a surviving tuple the absolute sum is at least \(J/2\).
This proves the bound, including the union over all
\(X^{o(1)}\) expressions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cubic88}]
First let \(\mathcal Z\) be constant. Unique factorisation
forces all three new exponents to vanish, so \(z'\) is
an old unit. For each such choice, discard tuples for which
a new prime divides \(z'-1\). Only \(X^{o(1)}\) rational
primes can occur, by the height bound. Equality of a form
norm to a fixed prime costs \(O(X^{2d-1})\) by the grid
bound. Over all choices this loss is negligible.
Now the sum in \eqref{eq:mass88} for the enlarged support
equals the corresponding sum for the old one. The fixed
bound for \(T\) therefore applies, even if the proposed
argument has new denominators. Both \(z'\) and \(t'\)
belong to a fixed finite list, hence so do the witnesses.
For sufficiently large new primes all such solutions are old.

In the nonconstant case apply Lemma~\ref{lem:sievecubic88}.
The six fractional linear functions are the six permutations
of \(0,1,\infty\) acting on \(z_0\).
At a place over \(q\) we have \(x_0,x'\equiv1\) and
\(z_0,z'\equiv1\). Only \(z_0\) and \(1/z_0\) remain.
The reciprocal gives
\[
             f(t')/f(t)=-x'/(x_0 z_0)\equiv-1\bmod q,
\]
a contradiction. Hence \(z'=z_0\) and
\(\lambda=x'/x_0=f(t')/f(t)\) is a \(T'\)-unit.
Both distances have no positive orders on \(T'\), so
their positive divisors coincide. In particular
\(M(t')=M(t)\). Outside \(T'\) both \(x'-1\) and \(x_0-1\)
are divisible by that common divisor to power \(b_0\).
If \(\lambda\ne1\), since \(x_0\) is a unit,
\[
 b_0 M(t)\le h(\lambda-1)
       \le h(f(t'))+h(f(t))+\log2
       \le 2C_1 M(t)+\log2 .
\]
We take \(b_0>2C_1+14\) as well as the initial requirement.
This contradiction proves \(\lambda=1\), giving \(t'=t\)
by injectivity and then \(x'=x_0\). The solution is unique
among the new ones, and is new because \(A/Q\) has a pole
at the prime of \(Q\).

The search can check complete lists over each finite
support by \eqref{eq:mass88}. Apply the schedule of
Theorem~\ref{th:units88} with \(k=2\) alone. The same
pairing, prime restrictions, sparsity, proper-subfield
intersection and count argument apply. At a fixed argument,
\(x/f(t)\) identifies the fibre with the affine line
minus \(0,-1\), as \(f(t)\ne0\). This proves the geometric
assertions as well.
\end{proof}

\begin{example}\label{ex:sieve88}
For a small instance of the exceptional permutation, take
\(s=3\), \(f=5\) and a place over five. Then
\(z_0=8/3\equiv1\bmod5\), and
\((1/z_0-1)/(z_0-1)=-3/8\equiv-1\bmod5\).
For the multiplicity check take the rational function
\(-4s(s+5)/25\). Its difference from one is
\(-(2s+5)^2/25\). The double zero at \(-5/2\) suffices
for the cubic cover to be geometrically integral, although
it would give no such argument for a square root.
For \(p=103\), the same rational function minus one
takes cube values or meets one of the two finite omitted
endpoints at just \(35\) of the \(103\) residues.
The exact counts for eight primes appear in
\path{verification88/cubic88.py}.
\end{example}

This method needs neither an effective linear \(abc\)
inequality nor a rank hypothesis. One infinite support works
simultaneously for every program and arity. For inputs
from a proper subfield, a solution contained in that
subfield would already occur on the empty support, which
the choice of \(b_0\) excludes. Thus even this reduction of
the degree does not descend to ordinary integer witnesses.

\subsection{Why degree three is necessary for finite counts}

We give a short argument for prime ideals individually,
including sets that are not stable under conjugation.
For higher ranks one can use binary planes through a given
point instead of an approximation theorem for integral points.

\begin{theorem}\label{th:optimal88}
Let \(K\) be a number field. Given a polynomial over \(K\)
of degree at most two in any positive number of variables,
one can compute a finite list of \(K\)-points containing
every solution over \(B_S\) whenever that solution set is
finite. The list is independent of the set of prime ideals
\(S\). If \(S\) is recursive, the exact finite set is thus
computable under the finiteness promise.
\end{theorem}

\begin{proof}
Complete squares and clear denominators to obtain affine
coordinates \(y=Dx+t\) with \(D,t\) integral over
\(\mathcal O_K\), \(\det D\ne0\), and equation
\[
         q(y_1,\ldots,y_r)+\sum_{j>r}\lambda_j y_j=c,
           \qquad q=\sum_{i=1}^r a_i y_i^2
\]
with integral coefficients and \(a_i\ne0\). There is a
nonzero integer \(m\) with \(mD^{-1}\) integral. A change
of \(y\) by a vector in \(m B_S^n\) therefore preserves
the allowed coset. A linear equation has either an easily
listed unique root in one variable, no point, or infinitely
many points by translation. For \(r>0\), if some
\(\lambda_j\ne0\), vary \(y_1\) by multiples of
\(m\lambda_j\) and compensate with \(y_j\). If all
\(\lambda_j=0\) and \(r<n\), vary a free coordinate.
Thus only full rank remains. In rank one list both possible
roots. If \(c=0\) list just the origin in the new coordinates,
since scaling a nonzero solution by integers one modulo \(m\)
would give infinitely many.

Suppose \(n=r\ge2,\ c\ne0\) and a point \(y\) exists.
If \(q\) is isotropic at some archimedean or inverted
place \(v\), there is a vector in \(y^\perp(K_v)\)
of norm \(-c\). Indeed choose a local isotropic vector
not orthogonal to \(y\) and scale it so its projection
onto \(K_v y\) is \(y\), then subtract \(y\).
Such a choice is possible because isotropic vectors span a
nondegenerate isotropic space. To see this split a hyperbolic
plane, and add a vector from that plane of the required norm
to each vector in its orthogonal complement.
By density choose \(w\in y^\perp(K)\) with \(q(w)\ne0\)
and \(-q(w)/c\) a square at \(v\). The binary plane
through \(y,w\) has form \(c\) times the norm on
\[
                 E=K[T]/(T^2+q(w)/c)
\]
and this algebra splits at \(v\).

When \(E\) is a field, its ring of integers localised
above \(S\) has a norm-one unit \(\epsilon\) of infinite
order. At a split archimedean place the ordinary unit
rank increases by Dirichlet's theorem. At a split inverted
place take \(\pi/\bar\pi\), with \(\pi\) generating a
principal positive power of one of the primes over that place.
If \(E=K\times K\), use \((u,u^{-1})\) for a unit of
infinite order in \(B_S\), available if \(S\ne\varnothing\)
by the same principal-power argument, or if the unit rank
of \(K\) is positive. The orbit of \(1\in E\), corresponding
to \(y\), then supplies infinitely many allowed points.
Indeed clear the denominators of the linear identification
from a \(\Z\)-basis of \(\mathcal O_E\) by an integer
\(m'\ne0\). A positive power of \(\epsilon\) is one modulo
\(mm'\) in the localisation, since this quotient is finite.
All its powers give the required congruence.

If \(S=\varnothing\) and the unit rank of \(K\) is zero,
the split case just omitted can be handled as follows.
For \(n=2\) and split form, write it as a product of two
integral linear forms up to a nonzero scalar.
Their values are integral factors of a fixed nonzero
element, a finite effective list since the unit group is
finite. For \(n\ge3\) we can ensure \(E\) is a field.
The nondegenerate form on \(y^\perp\) has dimension at
least two. At an auxiliary odd place of good reduction
where \(c\) is a unit it represents every nonzero residue
by a nondegenerate binary subform. Require \(-q(w)/c\)
to be a nonsquare unit there while retaining the original
local condition by weak approximation. This proves the
infinite-orbit assertion in this case as well.

It remains to bound solutions when the form is anisotropic
at every archimedean and inverted place. Then \(K\) is
totally real and the form is definite at every embedding,
so \(|\sigma y_i|\le\sqrt{|\sigma(c/a_i)|}\).
Put \(a=2\prod_i a_i\).
At an inverted place with a denominator of maximum order
\(e>0\), multiply the vector by a local uniformiser to
power \(e\) to get a primitive vector. Its value has order
at least \(2e\), and its partial derivative at a unit
coordinate has order at most \(\operatorname{ord}_v(a)\).
If \(e>\operatorname{ord}_v(a)\), Hensel's lemma gives
a nonzero local zero, a contradiction. Thus \(a y_i\)
are integral everywhere. The embedding bounds give a finite
box in the integral lattice. Enumerate it, include the finite
split binary list where applicable, undo the coordinate
change and test the equation. This list uses no information
on \(S\).
\end{proof}

\begin{corollary}\label{cor:sharp88}
On the ring in Theorem~\ref{th:cubic88} the minimum witness
count for all computably enumerable predicates with finite
fibres is two and the minimum witness degree is three, even
if arbitrarily many witnesses are allowed in the degree
comparison. Both minima are attained simultaneously with
one witness tuple at a true input.
\end{corollary}
\begin{proof}
A univariate equation is decidable by factorisation.
A quadratic representation with finite fibres would decide
membership by Theorem~\ref{th:optimal88}. Apply these
observations to the halting set on integer inputs and
use Theorem~\ref{th:cubic88} for the upper bounds.
\end{proof}

\section[A cubic with all primes over the support]{Counting on a cubic after inverting every conjugate prime}
\label{sec:fields89}

The construction of Theorem~\ref{th:cubic88} inverted just
one prime above each selected rational prime. We now invert
all of them. For a Galois ground field the resulting ring
is stable under every automorphism. An integer equation
must therefore respect conjugation. We specify the number
of solutions contributed by an entire orbit, then use one
fixed algebraic constant in the input to separate its members.

\begin{theorem}\label{th:fields89}
Let \(K/\Q\) be finite Galois of degree \(d\), let \(h\ge1\)
and let \(w\equiv1\bmod h\) be a prime greater than three
unramified in \(K\).
Let \(E\) be the degree \(h\) subfield of \(\Q(\zeta_w)\)
and put \(L=KE\). Fix a computable nondecreasing unbounded
function \(b\) on \(\mathbb N\). There is an infinite
recursive set \(S\) of rational primes with
\[
 \#(S\cap[1,X])\le b(X),\qquad
 \sum_{p\in S}p^{-\epsilon}<\infty\quad(\epsilon>0).
\]
All its primes split completely in \(K\) and are inert
in \(E\). Write \(A_F=\mathcal O_F[S^{-1}]\).
There is an integer polynomial \(P(c,Z,V)\), cubic in
the witnesses and linear in \(V\), with the following
properties.
\begin{enumerate}
\item For every program \(i\) and arity \(r\ge1\) there
is a polynomial \(J_{i,r}\) over \(\mathcal O_K\) so that,
simultaneously on every ring \(A_K\subseteq B\subseteq A_L\)
and every \(\mathbf t\in B^r\),
\[
 \#\{(Z,V)\in B^2:P(J_{i,r}(\mathbf t),Z,V)=0\}
   =
 \begin{cases}
    \# W_i(\mathbf t)&\mathbf t\in A_K^r,\\
    0&\text{otherwise}.
 \end{cases}
\]
All witnesses belong to \(A_K\). In particular \(A_K\)
is defined inside every such \(B\) with unique witnesses.
\item For integer coefficients throughout, there are
integer input polynomials giving instead, on \(A_K^r\),
\[
            \sum_{\sigma\in\operatorname{Gal}(K/\Q)}
                             \#W_i(\sigma\mathbf t)
\]
and again zero outside \(A_K^r\). Every invariant computably
enumerable predicate on \(A_K^r\) thus admits an integer
definition. One may prescribe exactly the size of the
stabiliser as the count at each affirmative input.
\end{enumerate}
Here the programs enumerate natural numbers on algebraic
tuples in an integral basis, and we count distinct outputs.
Every fibre at \(c\in A_L\) is the affine line minus
two distinct rational points over \(L\). The polynomials
are effective and independent of \(b\).
\end{theorem}

In particular \(h=1\) gives the cubic result on a ring
with a rational support, stable under all conjugations.
For \(K=\Q\), no algebraic constant is needed at any \(h\).
The rings then range from the rational localisation up to
the full localisation of the cyclic field \(E\).

\subsection{Keeping the height bound at higher residue degree}

Since \(w\) is totally ramified in the cyclotomic field,
\(E\cap K=\Q\) and \([L:K]=h\).
We use the prime patterns of Section~\ref{sec:cubic88}
over \(K\), but all height bounds and finite lists of
solutions will be taken over \(L\). Put \(n=dh\).
Choose a prime \(l>\max(3,n+1)\) different from \(w\)
and unramified in \(L\). Use an outer exponent which is
a sufficiently high power of \(l\) in
Theorem~\ref{th:cyclopair87}, with bound \(n\).
Instead of the quadratic factors there is now a cyclotomic
polynomial at each scale
\[
 G(X)=\prod_{j=1}^{n+1}\Phi_l(jX),\quad
 g(t)=G(1+qt),\quad f(t)=\Delta g(t)^{3D}.
\]
Choose an unramified rational prime \(q\ge5\) outside
the prime divisors of \(6lwG(1)G'(1)\), possible since
the factors have positive coefficients and \(G\) is
nonconstant. Take
\[
   \Delta=2^{a+1}3lqw,\qquad
   D\ \text{a positive even multiple of}\
                         \#(\mathcal O_K/\Delta\mathcal O_K)^\times .
\]
Take \(a\) as large as needed for the pairing, for the
height estimate below, and at least \(2+\nu_2(n)\).

For the prime generators in \(\mathcal O_K\) prescribe
a unit class \(\gamma\) modulo \(\Delta\), equal to five at
\(2^{a+1}\), one at \(3q\) and a rational primitive root
at \(l\). At \(w\) require its norm to be primitive in
\(\F_w^\times\), possible since the residue algebra is a
product of finite fields. If a generator has positive norm
a rational prime \(p\), omit ramified primes and those
below a fixed cutoff exceeding \(n+1+\Delta\).
Then \(p\) splits completely in \(K\) by normality and is
inert in \(E\) by its residue at \(w\). Each prime over
\(p\) in \(K\) therefore has exactly one extension to
\(L\), unramified of relative degree \(h\).
We have
\[
                  \nu_2(p^h-1)=2+\nu_2(n),
               \qquad p^h\not\equiv0,1\bmod l ,
\]
by comparing \(p^h\) with \(5^n\) at two and with the
\(n\)-th power of a primitive root at \(l\). These are
the conditions for pairing in \(A_L\).

The only possible roots of \(\Phi_l\) are primitive
\(l\)-th roots of unity, absent from \(L\) and from
every residue field of size \(p^h\) above \(S\).
Consequently every factor of \(g(t)\) has order
\((l-1)\min(0,\operatorname{ord}_{\mathfrak p}(1+qt))\)
there. At each complex embedding all but at most one factor
satisfy
\[
           |\Phi_l(jz)|\ge c_0\max(1,|z|)^{l-1},
                   \qquad z=\sigma(1+qt),
\]
for an effective \(0<c_0\le1\). Indeed the root circles
have distinct radii \(1/j\). Outside a fixed disc use the
leading coefficients, and inside it take the positive
minimum over pairs of the maximum of the two normalised
absolute values. This minimum is effective by real algebraic
comparison. One index works at every embedding. Thus with
\(M(t)=n^{-1}\log N^+(f(t))\) computed in \(L\),
the product formula as in \eqref{eq:heightunits88} gives
\[
 M(t)\ge\log\Delta+
   3D\max\{0,\log c_0+(l-1)h_{\rm abs}(1+qt)\}.
\]
Here \(h_{\rm abs}\) denotes the absolute logarithmic height,
to distinguish it from the relative degree. Increasing \(a\)
before choosing \(D\) ensures
\(M(t)\ge1+6h_{\rm abs}(t)\), for instance by the same
bound on \(\log\Delta\) as in Section~\ref{sec:cubic88}.
Hence \(h_{\rm abs}(f(t))\le C_1 M(t)\) effectively.
At all places above \(q\), \(g(t)\equiv G(1)\) is a unit
and its divided difference in \(1+qt\) is a unit by
\(G'(1)\). Exactly as there, \(f\) is injective on \(A_L\)
and \(f(t')/f(t)\equiv1\bmod q\) there locally.

Use \eqref{eq:cubic88} in its original form
\[
 x=1+f(t)^{b_0}(1+qZ),\qquad y=x+f(t),\qquad
                      P(t,Z,V)=Vxy-1.
\]
All hypotheses of the height argument
\eqref{eq:large88}--\eqref{eq:mass88} and
Lemma~\ref{lem:ratio88} now hold in \(L\), taking as
inverted places the full set over each rational prime.
In particular for \(b_0>2C_1+14\) the quotient \(z=y/x\)
has height exceeding \(10M(t)\). Increase \(b_0\) to
exclude the entire empty-support list in \(L\).
The joint lists of inputs and witnesses over finite supports
are effective, and on any fixed number of primes of norms
\(O(X^{O(1)})\) the logarithmic heights of \(x,y,z,t\)
are at most \(X^{o(1)}\).

\subsection{Separating the conjugate prime generators}

Suppose the current rational support is \(T\) and a new
solution is required at \(t\in\mathcal O_K[T^{-1}]\).
In the search retain a totally positive generator for
each selected prime of \(K\), meaning positive at every
real embedding. When one generator is chosen include all
of its conjugates. Write \(f(t)=a_0/d_0\) as in
Section~\ref{sec:cubic88}, using these generators to clear
the denominator. The denominator orders are multiples
of \(3D\), so \(d_0\equiv1\bmod\Delta\). Since \(D\) is even,
both coefficients are positive at real places.

Use the three forms \(Q,A,d_0 A+a_0Q\) of
\eqref{eq:triple88} over \(\mathcal O_K\), with
the same congruences there, and require their values to
be prime generators of class \(\gamma\).
The local checks for \eqref{eq:triple88} use only that
\(a_0\equiv0,\ d_0\equiv1\bmod\Delta\), coprimality,
and that the extra prescribed primes away from \(T\)
divide \(a_0\). Thus the check includes the new prime \(w\).
The count from Kai's theorem~\cite[Theorem~12.1 and
Remark~12.3]{Kai88} as applied in \eqref{eq:countprimes88}
is \(\gg X^{2d}/(\log X)^3\) in a fixed dilated box with
distinct rational prime norms comparable to \(X^d\).
At complex places the third form cannot vanish at the centre
\(Q=1,A=2\), since \(f(t)\ne-2\) by its order at \(q\).

Let \(T'\) adjoin these three rational primes.
Over \(L\) each new prime ideal is generated by exactly
one of the \(3d\) displayed values and their conjugates.
Indeed the \(d\) conjugates give distinct primes of \(K\)
because the rational prime splits completely, and each
stays prime in \(L\). There is an intended solution with
\[
           x_0=A/Q,\qquad z_0=1+f(t)Q/A
\]
and also every conjugate of this solution.
We show that, outside a negligible subset of prime tuples,
these are exactly the new solutions in
\(\mathcal O_L[(T')^{-1}]\), even with the argument allowed
to vary in that ring.

For each \(\sigma\in G_K:=\operatorname{Gal}(K/\Q)\)
consider the variables
\(Q_\sigma=\sigma Q,\ A_\sigma=\sigma A\) and
\(s_\sigma=A_\sigma/Q_\sigma\).
In an integral basis of \(K\) these \(2d\) variables
\(Q_\sigma,A_\sigma\) are independent linear coordinates
over \(L\) by separability. Write \(f_\sigma=\sigma f(t)\).
As in Lemma~\ref{lem:sievecubic88}, the possible first units
and quotients \(x',z'\) are specialisations of
\(X^{o(1)}\) pairs \(\mathcal X,\mathcal Z\) of expressions.
Each expression is a product of integer powers of these
\(3d\) forms times an old unit in \(L\).
This uses the height bound just proved, the bounded heights
\(O(\log X)\) of the generators, and the lattice of old
units. In particular
\[
 \mathcal Z=c\prod_{\sigma\in G_K}
       Q_\sigma^{n_\sigma}s_\sigma^{a_\sigma}
                         (s_\sigma+f_\sigma)^{b_\sigma}.
\]
All absolute exponents and the height of the nonzero
scalar \(c\in L\) are \(X^{o(1)}\).
We still require \(\mathcal X(\mathcal Z-1)/\Delta\)
to specialise to a cube, this time over \(L\).

\begin{lemma}\label{lem:conjugates89}
Apart from \(O(X^{2d-1/5+o(1)})\) integral tuples in total,
a nonconstant \(\mathcal Z\) passing this cube test must
be a fractional linear function of a single \(s_\sigma\)
mapping \(0,-f_\sigma,\infty\) bijectively to
\(0,1,\infty\).
\end{lemma}
\begin{proof}
Use the sieve of Lemma~\ref{lem:sievecubic88} with auxiliary
primes splitting completely in the normal closure of
\(L(\sqrt{-3})\), discarding also divisors of the determinant
of the embedding matrix. At one chosen place over each such
prime \(p\) all \(2d\) coordinates reduce independently
and uniformly as the integral basis coordinates run over
\(\F_p^{2d}\). Discard the same bad scalar reductions as in
that proof. In counting allowed residues we may include all
zeros of the \(3d\) forms at cost \(O_d(1/p)\) in proportion.
On the complement we can use \(Q_\sigma,s_\sigma\) as
coordinates.

If some \(n_\sigma\ne0\), vary just \(Q_\sigma\).
The zeros of \(\mathcal Z-1\) away from zero and infinity
are simple and \(\mathcal X\) is a unit there. Otherwise
vary one \(s_\sigma\) whose factor is nonconstant.
If its degree is at least two, the three-fibre argument
and logarithmic derivative in Lemma~\ref{lem:sievecubic88}
give a zero of multiplicity one or two off the three
endpoints for every fixed choice of the other coordinates.
The exponents are smaller than \(p\) in absolute value and
the same is true for all their relevant sums.

If the degree is one, the remaining endpoint, other than
the zero and pole, must map to one to evade this argument.
With only one nonconstant factor this is the same scalar
condition as in that lemma, at cost \(X^{o(1)}\) more
excluded primes unless the asserted identity holds.
With another nonconstant factor it is a nontrivial
equation in the other coordinates. More explicitly, fix
all but one other nonconstant \(s_\tau\). Its monomial
\(s_\tau^{a_\tau}(s_\tau+f_\tau)^{b_\tau}\) must have a
specified nonzero value. This excludes from the argument
a proportion at most \(X^{o(1)}/p\) of all choices.
Here the endpoint value was taken for the fractional
linear function after cancellation, so it is finite and
nonzero.

On every remaining slice the cube-root cover is geometrically
integral and its genus is \(X^{o(1)}\) as in the cited lemma.
Off the zeros and poles each nonzero cube value has three
rational preimages, since \(p\equiv1\bmod3\).
The allowed proportion is thus at most
\(1/3+X^{o(1)}p^{-1/2}<1/2\) for large \(X\), including the
exceptional coordinates. The same second moment on the
\(2d\) integral basis coordinates proves the result.
\end{proof}

Suppose first that \(\mathcal Z\) is constant. Its expression
uses no new primes, by unique factorisation in the independent
coordinates. As in the proof of Theorem~\ref{th:cubic88},
exclude prime tuples for which one of the new rational primes
lies under a divisor of \(z'-1\) of positive order.
There are only \(X^{o(1)}\) such rational primes over all
the constant expressions with \(z'\ne1\), by their heights.
Each norm equality costs \(O(X^{2d-1})\) points.
Now the old logarithmic bound in \eqref{eq:mass88} applies
to the old unit \(z'\) over \(L\). Only a fixed finite list
of solutions is possible and none requires new primes for
large \(X\).

In the other case the six functions of the lemma act by
permutations of \(0,1,\infty\) on \(\sigma z_0\).
At every place above \(q\), \(z'\) and \(\sigma z_0\) are
one modulo \(q\). The only possibilities are \(\sigma z_0\)
and its reciprocal. The reciprocal would give
\[
 f(t')/f(\sigma t)=-x'/\big((\sigma x_0)(\sigma z_0)\big)
                                      \equiv-1\bmod q ,
\]
contradicting the congruence for ratios of \(f\).
Thus \(\lambda=x'/(\sigma x_0)=f(t')/f(\sigma t)\)
is a unit. Both distances have no positive orders over \(T'\),
so their positive divisors agree, and \(M(t')=M(\sigma t)\).
If \(\lambda\ne1\), divisibility of \(x'-1\) and
\(\sigma x_0-1\) outside the support gives
\[
 b_0 M(\sigma t)\le h_{\rm abs}(\lambda-1)
             \le 2C_1 M(\sigma t)+\log 2,
\]
an impossibility. Injectivity yields \(t'=\sigma t\), and
the witnesses are uniquely determined by \(x'=\sigma x_0\)
and \(t'\). This proves the assertion about new solutions.
There are exactly \(d\) distinct triples of argument and
witnesses, because the denominator prime of \(A/Q\) has
\(d\) distinct conjugates. None is old.

\subsection{Counting the orbit}

\begin{proof}[Completion of the proof of Theorem~\ref{th:fields89}]
Use fixed binary trees of the pairing polynomial on \(A_L\)
from Theorem~\ref{th:cyclopair87}. Tag the result by pairing
it with an ordinary nonnegative integer encoding the program,
the arity and a bit. On the first choice of bit include a
fixed integral primitive element \(\theta\) of \(K\) in
the tree before the input tuple. On the second use just
the input tuple. In the latter case the whole polynomial
has integer coefficients.

Over the current localisation of \(K\) enumerate the requests
for both tags exactly as in Theorem~\ref{th:units88}, one
per distinct output at each tuple. For a request take the
corresponding code as \(t\). Adjoin the three rational
primes of one successful block. The finite comparison in
the search is over the old and new localisations of \(L\)
and requires the exact change just proved, including every
conjugate. The negligible losses are smaller than the prime
count. This proves termination of each search. Use the
cutoffs of that theorem with the current total number of
rational primes, giving the same recursiveness and sparsity.
No solution occurs initially and every eventual solution
occurs at a finite stage. There are infinitely many requests.

Every contribution to the count at a code equals the
\(\sigma\)-conjugate of the solution added for one request,
for a unique \(\sigma\in G_K\) for that request.
The integer pairing commutes with field embeddings.
At the first tag, injectivity forces
\(\sigma\theta=\theta\), hence \(\sigma=1\), and then
identifies the input exactly. At the second tag it identifies
the queried input with the conjugate of the source tuple.
For each \(\sigma\) the number of contributions is therefore
the number of outputs at the inverse conjugate. This proves
both counts and shows that inputs outside \(A_K^r\) cannot
contribute, even when searching in \(A_L\).
All solutions lie in \(A_K\), so the intermediate rings give
the same results. For an invariant predicate let its program
print zero just on accepted tuples that are least in their
finite orbit under a fixed computable order. The sum then
counts exactly the stabiliser at an accepted tuple.
Finally \(x/f(t)\) identifies the fibre over any \(t\in A_L\)
with the affine line minus \(0,-1\).
\end{proof}

\begin{corollary}\label{cor:fields89}
For every \(K,E,L\) as in Theorem~\ref{th:fields89},
all computably enumerable predicates on tuples from \(A_L\)
have single-fold definitions with \(h+1\) witnesses and
coefficients in \(\mathcal O_L\). The same number suffices
to represent the number of distinct outputs of any program.
In particular \(h=2\) and \(h=3\) give three and four
witnesses respectively, independently of the degree of \(K\).
\end{corollary}
\begin{proof}
The fields \(K,E\) have coprime discriminants, so an integral
basis \(1,\omega_2,\ldots,\omega_h\) of \(E\) is an integral
relative basis of \(L/K\). Indeed at every rational prime
at least one integer algebra is finite \'etale after
localisation. The tensor product is then finite \'etale over
a normal ring and hence normal, with fraction field \(L\).
Invert \(S\). Pair the input tuple over \(A_L\) into a single
element \(c\) using the same pairing as above. Introduce
\(h-1\) witnesses \(v_2,\ldots,v_h\), and pass
\[
                c-\sum_{j=2}^h\omega_j v_j,\quad
                          v_2,\ldots,v_h
\]
as the arguments in part (i). Since every argument must
belong to \(A_K\), these are exactly the unique relative
coordinates. The program reconstructs \(c\), finds the
tuple by enumerating \(A_L\) and runs the original program.
The search succeeds on all supplied codes. The argument
also preserves counts for finite systems by printing
distinct codes for distinct solutions.
\end{proof}

For example take \(K=\Q(\mathrm i)\), \(w=7\), and the
cyclic cubic subfield \(E\) of \(\Q(\zeta_7)\).
The rational prime \(17\) splits in \(K\) and is inert in
\(E\), since its residue three modulo seven generates the
multiplicative group. It illustrates the decomposition,
without satisfying the large cutoff. The cubic in
Theorem~\ref{th:fields89} gives single-fold definitions over
the localised Gaussian integers using their coefficients.
Passing to the larger ring in that theorem adds no witnesses
to these definitions. The corollary concerns new inputs
from the larger ring itself. Neither assertion supplies
ordinary integer witnesses or a positive-density support.

The script \path{verification89/fields89.py} checks the
residue-degree conditions of the example at a small set of
parameters. For the mixed product of two fractional linear
factors it obtains \(37631\) cube values among \(112225\)
nonexceptional pairs over \(\F_{337}\), and \(58801\) among
\(175561\) over \(\F_{421}\). In these two counts zero is
included. On a conjugation-stable list of \(81\) inputs it
checks both the stabiliser multiplicity and the separation by
a fixed primitive element. These tests do not construct the
infinite support.

\section{Quadratic equations and Frobenius classes}
\label{sec:units89}

The finite-fibre hypothesis of Corollary~\ref{cor:sharp88}
can be dropped by choosing the support more carefully.
We first describe the arithmetic questions that suffice for
quadratic equations on an arbitrary infinite recursive support.
We then use this reduction to preserve the counts in
Theorem~\ref{th:fields89}.

\begin{definition}\label{def:rank89}
Fix \(K\) and an infinite recursive set \(S\) of its prime
ideals. Write \(Q_r(B_S)\) for solubility of one polynomial
over \(\mathcal O_K\) of degree at most two in any finite
number of unknowns in \(B_S\), with quadratic part of
rank \(r\) over \(K\). Denote their union by \(Q(B_S)\).
The coefficients may equivalently lie in \(K\), by clearing
denominators. For \(a\in K^\times\) let
\[
 \mathcal N_S(a)\quad\Longleftrightarrow\quad
       a\notin K_v^{\times 2}\text{ for some }v\in S .
\]
For a finite Galois extension \(E/K\) and a conjugacy class
\(C\), let \(\Phi_S(E,C)\) ask whether some \(v\in S\)
unramified in \(E\) has arithmetic Frobenius in \(C\).
A positive truth table is a computable finite expression in
the answers to queries, using only conjunction, disjunction
and the two truth constants.
\end{definition}

\subsection{Quadratic equations by rank}

We give details of the reduction because the primes inverted
here need not include all the places above a rational prime.
We use the local and global representation theorems of
Colliot-Th\'el\`ene and Xu~\cite{CTX}, the quaternion norm
and approximation theorems in~\cite{Voight}, and ray class
reciprocity~\cite{MilneCFT}. All fields are given by exact
arithmetic in finite bases. The finite computations below
can use ordinary algorithms for ideals, units and class groups.
For clarity, a ray group can be computed from a class group,
unit residues and signs. A required ray field can also be
found by enumeration. Enumerate abelian extensions of the
computed ray group order and test that their conductors
divide the modulus by the local ramification groups and the
real places. The existence and uniqueness theorems of class
field theory identify the result. To compute an Artin map,
factor coprime ideal representatives and compute Frobenius.

\begin{proposition}\label{prop:quad89}
Uniformly for \(S\) as above, the ranks other than two and
three are jointly decidable. Rank three reduces to at most
one positive query to \(\mathcal N_S\). Rank two reduces by
a positive truth table to \(\Phi_S\), with the tests for
primes in a specified finite set made directly using \(S\).
\end{proposition}

\begin{proof}
Use the change \(y=Dx+t\) from Theorem~\ref{th:optimal88}.
Describe the image of \(B_S^n\) inside \(B_S^n\) by
enumerating its residues modulo \(m B_S\), where \(mD^{-1}\)
is integral. This is exact because adding \(m B_S^n\)
preserves the image. The quotient is the product of the
finite local quotients at \(v\mid m,\ v\notin S\).
Work with one resulting coset at a time. If a radical
variable has a nonzero linear coefficient \(\lambda\),
test the equation modulo \(m\lambda B_S\). Correct the
error by changing that variable by a multiple of \(m\).
Otherwise discard the free coordinates. Constants and
one-variable equations are decidable directly. We are left with
\begin{equation}\label{eq:ball89}
  q(y)=c,\qquad y\in a+m B_S^r,\qquad
  q(y)=\sum_{i=1}^r A_i y_i^2,\qquad A_i\ne0 ,
\end{equation}
where \(a\) is integral and all coefficients are integral.

For \(c=0\) test the origin. A split binary cone gives two
lines, handled by linear algebra over \(K\) and congruences
in fractional ideals. In detail, on a line \(y=t u\) the
allowed \(t\)'s are intersections of translates of fractional
ideals at the noninverted places. Only finitely many places
differ from the integral condition, and the Chinese remainder
theorem in a fractional ideal suffices. For \(r\ge3\) test
isotropy by Hasse--Minkowski. In the isotropic case weak
approximation on the nonzero cone follows from the dense
chart \(uv=q'(w)\), \(u\ne0\), obtained by splitting a
hyperbolic plane. This chart is dense at smooth local points
by local parameters. At a place admitting zero in the coset
one may scale down a nonzero isotropic vector. Approximate
at the finitely many noninverted places dividing \(m\),
then multiply by an algebraic integer congruent to one
there to the required precision and clearing the remaining
denominators elsewhere. The ideals involved are coprime.

For \(c\ne0,\ r\ge3\) test existence over \(K\) by applying
Hasse--Minkowski to \(q\perp\langle-c\rangle\), using a
hyperbolic chart to avoid a zero last coordinate. Find a
point \(e\) by enumeration. At noninverted finite places
require the local integral coset in \eqref{eq:ball89}.
Only primes of \(m\) or poles of \(e\) can cause a failure.
A failed local test is detected at finite precision by
compactness. At any smooth solution one partial derivative
has finite valuation \(t_0\), so an approximate zero to
valuation greater than \(2t_0+h\) certifies a lift retaining
precision \(h\). This also handles the preceding cone test
on a coset excluding zero.

In rank at least four take a good odd \(v_0\in S\), where
\(q\) is isotropic by reduction and lifting. Multiply \(e\)
by \(\delta\in\mathcal O_K\) supported on \(S\) to clear
its poles there, taking generators of principal powers of
the finitely many necessary prime ideals. For the target
\(\delta^2 c\) use \(\delta e\) at inverted places and
multiply the given local points by \(\delta\) elsewhere.
Theorem 6.1 of~\cite{CTX}, for representation of the unary
form with that coefficient, gives a point integral away
from \(v_0\), approximating the specified points at all
noninverted divisors of \(m\). Divide by \(\delta\).

\subsubsection*{The one sign in rank three}
Write \(q=\langle A,B,C\rangle\) and \(a_*=-ABCc\).
In the quaternion algebra \(\mathcal D=(-BC,-AC)_K\)
send \(y\) to \(w=Ay_1 i+By_2 j+y_3ij\). Then
\(\operatorname{nrd}(w)=ABCq(y)\) and \(w^2=a_*\).
Use \(e\) also for the reference quaternion. An invertible
conjugator taking \(e\) to \(w\) is \(e+w\) when its norm
is nonzero. Otherwise take \((e-w)u\) for an invertible
pure quaternion \(u\) perpendicular to \(e\).
Indeed \(ue=-eu\) and the two norms of \(e\pm w\) sum to
\(4\operatorname{nrd}(e)\). The centraliser is the quadratic
\'etale algebra generated by \(e\). Consequently
\[
         \epsilon_v(w)=(\operatorname{nrd}(\alpha),a_*)_v,
               \qquad w=\alpha e\alpha^{-1},
\]
is independent of the conjugator and classifies the orbits
of \(\operatorname{SL}_1(\mathcal D)(K_v)\). Equality of
signs says precisely that a centraliser norm corrects the
quotient of the two conjugator norms.

Take a finite set \(W\) containing the dyadic places, poles
of \(e\) and divisors of \(ABCcm\). Outside \(W\) each
integral point has sign \(+1\). One of \(e\pm w\) has unit
norm and the perpendicular lattice to \(e\) is unimodular,
so \(u\) may have unit norm in the sense of valuation zero.
Two units have trivial Hilbert symbol at an odd place.
On the admitted local points at \(v\in W\setminus S\)
compute the possible signs by subdividing residue balls.
The conjugator formulas with nonzero norm give open sets
of constant sign after sufficiently fine subdivision, since
units congruent to one to precision \(>2v(2)\) are squares.
Use a Hensel certificate within such a ball or discard
nonsolutions by congruences. Compactness gives termination,
as every solution has a neighbourhood with a certified
sign and every nonsolution has a discarded neighbourhood.

If these local sets are nonempty, a global point exists
exactly when at least one of the following holds.
\begin{enumerate}
\item The finite sets allow a product of signs equal to \(+1\).
\item \(\mathcal N_S(a_*)\) holds.
\item Some real place splits \(\mathcal D\) and has \(a_*<0\).
\end{enumerate}
Necessity follows by reciprocity applied to a global
conjugator. For sufficiency, correct a negative product
at a single place in the second or third case. The reduced
norm is onto at finite places and split real places. Use
positive reduced norms at real division places. Prescribe
all remaining signs as positive.

Here are details ensuring that no class group condition is
lost. Enlarge \(W\) by the correcting finite place if needed.
Choose \(b\in K^\times\) by weak approximation with local
square classes producing these signs on \(W\) and the chosen
signs of the norms at the real places. Let \(I\) be the
part of \((b)\) away from \(W\). Take a prime outside \(W\)
in the class of \(I\) for the narrow ray modulus supported
at \(W\) with exponents \(>2v(2)\). Such primes exist by
Chebotarev. Its quotient by \(I\) is generated by a totally
positive element locally congruent to one at this precision.
Multiply \(b\) by that generator. All unchecked symbols
are now positive except possibly at the new prime, where
reciprocity forces the same sign. The global quaternion
norm theorem~\cite[Chapter 14]{Voight} supplies a conjugator
of this norm. Its image \(e'\) of \(e\) lies in the desired
orbit at each noninverted finite place. Take a finite place in \(S\)
where \(\mathcal D\) splits and use strong approximation for the norm-one
group away from it and infinity~\cite[Chapter 28]{Voight}.
At finitely many places approximate local conjugators of
\(e'\) into the desired cosets, including all exceptional
places and poles of \(e'\) outside \(S\). Elsewhere the
integral norm-one groups preserve integrality at good places.
This is an open condition in the restricted product and gives
the required global point. All cosets for the original equation
use the same \(a_*\), so only one query is needed.

\subsubsection*{Transferring the denominators in rank two}
Let \(q=Ay_1^2+By_2^2\) and \(c\ne0\).
In the quadratic \'etale algebra \(L=K[\theta]\),
\(\theta^2=-AB\), write
\[
       z=Ay_1+\theta y_2,\qquad z\bar z=Ac .
\]
Use the maximal order of \(L\), the product order in the
split case. The image of the integral lattice is a full
sublattice. Choose a nonzero integer \(M\) so that
\(M\mathcal O_L\) lies in the image of \(m\mathcal O_K^2\).
At noninverted places the permissible \(z\)'s are integral
and form a finite list of residues modulo \(M\) there.
Include in \(W\) the divisors of \(MAc\), the ramified
places of \(L/K\), and the places ramified in the normal
closure over \(K\) of the ray field of \(L\) modulo \(M\).
In the split case use the ray field of \(K\).
Outside \(W\) there is no residue condition.

At \(v\notin W\) an inert place forces zero valuation on
\(z\). At a split place the two valuations are \(k,-k\).
They can be nonzero only at inverted places. Classify a
choice of first prime \(\mathfrak P\) above a split \(v\)
by its ray class modulo \(M\) in \(L\). For \(L=K\times K\)
use the first component and the ray class of \(v\) in \(K\).
Each class occurs at split places outside \(W\) by
Chebotarev. Indeed a ray automorphism extends to the normal
closure fixing \(L\), and a place with the resulting
Frobenius has a choice of prime giving that automorphism.
The condition on the base place is a finite union of
conjugacy classes. Thus asking whether the class occurs
over \(S\setminus W\) uses only positive Frobenius queries
with a finite exclusion. In this proposition for general
\(S\), interpret a query with finite exclusions by adjoining
a quadratic extension ramified at every excluded place.
Choose a nonsquare of odd valuation at the excluded places
by approximation, compute all additional ramified places
and check those directly for membership and the original
Frobenius condition. For the rest take the inverse image
of the desired classes in the compositum.

If \(\mathfrak P'\) has the same class as \(\mathfrak P\),
write \(\mathfrak P'/\mathfrak P=(\eta)\) with
\(\eta\equiv1\bmod M\). Multiplication by
\((\eta/\bar\eta)^k\) moves the pair \(k,-k\) to the new
place without changing the norm or any required residue.
In the split case use \((\eta^k,\eta^{-k})\).
One representative place per available class suffices.
These representatives need not themselves belong to \(S\).
Choose them effectively, distinct outside \(W\), by
enumeration, before knowing any query answers. Given any
selected subset of classes, test solubility with the finite
support consisting of their representatives and \(S\cap W\).
A solution over \(B_S\) transfers to this test for the set
of available classes. Conversely, when all selected classes
are available, transfer each pair back to a place of \(S\).
The transfers add divisors, so coincident target places
cause no difficulty.

For completeness, on a finite support \(T\) first list
the possible ideals of \(z\) off \(T\). The nonnegative
orders over each noninverted place have their residue-degree
weighted sum prescribed by \(Ac\), giving a finite list.
Test principality modulo the classes above \(T\), obtaining
a generator \(z_0\) in the localisation when possible.
All candidates are \(z_0\) times a unit of this localisation.
Unit generators follow from ordinary units and a basis
of the lattice of relations among the inverted prime
classes. The equation that the unit norm equal
\(Ac/(z_0\bar z_0)\) is a linear system in the finitely
generated \(T\)-unit group of \(K\). Coordinates in known
generators may also be found by exhaustive search after
checking membership by valuations. Simultaneously impose
the permitted residues by enumerating exponents modulo
the exponent of the finite residue unit group away from
\(T\). Solve by integer linear algebra, including torsion.
This retains the exact norm, even when \(z_0\) is a
nonunit modulo \(M\). Take the disjunction over the
successful subsets of the conjunctions asserting availability
of their members. This proves the positive reduction.
\end{proof}

\section[Uniform decisions over all number fields]{A rational support with decidable quadratics over every number field}
\label{sec:uniform89}

We combine the choice of rational primes in
Theorem~\ref{th:fields89} with the decision procedure in
Proposition~\ref{prop:quad89}. Here there are no markers.
The positive Frobenius conditions can be imposed on
rational primes, even when the cubic is constructed using
prime elements of \(K\).

\begin{theorem}\label{th:uniform89}
In Theorem~\ref{th:fields89} the same \(S\) can be required
to have the following property. For every number field \(F\)
and every order \(\mathcal A\subseteq\mathcal O_F\),
solubility of one equation of degree at most two over
\(\mathcal A[S^{-1}]\) is decidable, uniformly in \(F\),
an integral basis of the order and the equation over \(F\).
There is no bound on the number of variables.
Moreover for every intermediate field \(K\subseteq F\subseteq L\)
and every order \(\mathcal A\) in \(F\), over
\(\mathcal A[S^{-1}]\) the least degree
for undecidability is three and the least number of
unknowns is two, attained together with integer coefficients.
\end{theorem}

\begin{proof}
Write \(H_K\) for the narrow ray field of \(K\) for the
modulus in Theorem~\ref{th:fields89}, with the specified
class \(\sigma_K\) of a totally positive lift of its
\(\gamma\). Let \(N/\Q\) be the normal closure of \(H_K\).
Let \(C_0\) be the union of conjugacy classes in
\(\operatorname{Gal}(N/\Q)\) meeting the set of elements
fixing \(K\) and restricting to \(\sigma_K\) on \(H_K\).
Away from ramification, a rational prime belongs to this
condition exactly when some degree-one prime of \(K\)
above it has a generator of the prescribed class.
Indeed one may choose a place of \(N\) to realise any
conjugate of Frobenius, and \(K/\Q\) is Galois.
In particular every such rational prime splits completely
in \(K\) and is inert in \(E\), by the norm residues.
Exclude the finite ramified set of \(N\) throughout.

\subsubsection*{An auxiliary rational prime}
Fix the old finite rational support and any nonempty
conjugacy class in a finite Galois extension of \(\Q\)
containing \(N\), mapping into \(C_0\). Among the primes
of this class in \([X^d,2X^d]\) one can choose arbitrarily
large \(p\) for which adjoining all places over \(p\)
introduces no new cubic solution over the localisation of
\(L\), even with varying argument. To see this, choose for
each such \(p\) one generator \(\pi\) in \(K\) as above.
Balancing by units in the narrow ray kernel puts all of
them in a basis box of side \(O(X)\). Chebotarev thus gives
\(\gg X^d/\log X\) distinct candidates.

The new places of \(L\) are generated by the \(d\) elements
\(U_\tau=\tau\pi\), for \(\tau\in\operatorname{Gal}(K/\Q)\),
because the primes of \(K\) above \(p\) remain prime in \(L\).
The height and unit estimates of Theorem~\ref{th:fields89}
give at most \(X^{o(1)}\) pairs
\[
    \mathcal X=c_1\prod_\tau U_\tau^{a_\tau},\qquad
    \mathcal Z=c_2\prod_\tau U_\tau^{n_\tau}
\]
for \(x,z\). The \(c_i\) are old units in \(L\) of heights
\(X^{o(1)}\). If \(n_\tau\ne0\), freeze all the other
coordinates at nonzero residues and vary \(U_\tau\).
As in Lemma~\ref{lem:conjugates89}, at the split sieve
primes these conjugate coordinates are independent by
the embedding determinant. The function
\(\mathcal X(\mathcal Z-1)/\Delta\) has a simple zero
off zero and infinity, since the residue characteristic
exceeds \(|n_\tau|\). Its cube test leaves at most half
the residues for large \(X\), including coordinate zeros
and exceptional residues, by the same curve bound.
The centred second moment of Lemma~\ref{lem:sievecubic88}
in \(d\) basis coordinates bounds the exceptional generators
by \(O(X^{d-1/5+o(1)})\) in total.

When all \(n_\tau=0\), discard rational primes below positive
divisors of any \(c_2-1\ne0\). This costs \(X^{o(1)}\)
primes. The old logarithmic estimate in \eqref{eq:mass88}
now gives a fixed finite list, whose denominators can also
be avoided, as in Theorem~\ref{th:fields89}. This proves
the auxiliary assertion. Search using the effective
complete lists over the finite localisations of \(L\).

\subsubsection*{The rational Frobenius conditions}
Intersperse the original requests with the following steps.
Visit every finite Galois extension \(M/\Q\) and conjugacy
class \(C\) infinitely often. If there is an element of
\(\operatorname{Gal}(MN/\Q)\) projecting into \(C\) and
\(C_0\), adjoin one auxiliary rational prime of its class.
Use the original sparsity cutoffs on all additions.
The assertion just proved preserves the entire count in
the larger field. As before the enumeration of tuples
includes any that acquire denominators during these steps.
All prime blocks already lie over \(C_0\). Consequently
the rational primes of \(S\) unramified in \(M\) with
class \(C\) are either absent or infinite, according to
this effective compatibility test.

Now let \(F\) be arbitrary. Put \(T_F=\{v:v\mid p,\ p\in S\}\).
We can decide \(\Phi_{T_F}(D,C)\) for every finite Galois
extension \(D/F\). Take its normal closure \(M/\Q\).
Above rational primes ramified in \(M\), check the finitely
many places directly. For the other primes enumerate
\(g\in\operatorname{Gal}(M/\Q)\). Let \(j\) be the least
positive exponent with \(g^j\) fixing \(F\) pointwise.
Keep \(g\) if \(g^j|_D\in C\). Indeed for a place of \(M\)
with rational Frobenius \(g\), its residue degree over
\(\Q\) is the order of \(g\), and the decomposition group
over \(F\) is the intersection of \(\langle g\rangle\)
with \(\operatorname{Gal}(M/F)\). The place below in
\(F\) has residue degree \(j\) and its Frobenius on
\(D\) is \(g^j|_D\). All choices of a place above the
rational prime are accounted for by using every conjugate
of \(g\). Test the retained classes for compatibility as
above. In particular quadratic nonsplitting is decidable
by also checking ramified places. Proposition~\ref{prop:quad89}
applies to \(T_F\).

Finally take a positive integer \(m\) with
\(m\mathcal O_F\subseteq\mathcal A\).
The image of \(\mathcal A[S^{-1}]\) modulo
\(m\mathcal O_F[S^{-1}]\) is computable by taking
the image of the order in the finite quotient and
discarding the components over inverted primes.
The whole ring is the preimage of this finite list.
Substitute each residue tuple plus \(m\) times unrestricted
variables in \(\mathcal O_F[S^{-1}]\), preserving degree.
This proves the uniform decision assertion.

\subsubsection*{Keeping both witnesses in an order}
Make one refinement of the original prime blocks from
the beginning. Allow the program index to include a
positive integer \(m\) as an ignored part of its code.
Whenever the code \(t\) of a requested solution lies
in \(\Z\), the distance \(f=f(t)\) is a rational integer.
For each rational prime \(p\mid m\) not yet inverted
choose an ordinary integer \(Z_0\) making
\[
        x_*=1+f^{b_0}(1+qZ_0),\qquad x_*+f
\]
units at \(p\). When \(p\mid f\) both reduce to one.
Otherwise \(p\nmid 6q\) since \(6q\mid\Delta\), so
at most two forbidden residues have to be avoided.
At every prime of \(K\) above \(p\) impose the stronger
local condition
\[
             A\equiv x_*Q\bmod m q f^{b_0},\qquad Q
             \text{ a unit}.
\]
This refines the original congruence, because
\(x_*-(1+f^{b_0})=q f^{b_0} Z_0\).
Take \(Q\) in its original class there. The denominator
\(d_0\) is one and all three forms are units. At primes
of \(\Delta\) the original class of all three forms is
preserved. Thus the proof with prime tuples applies on
this finer fixed coset, and we may take all new primes
larger than the prime divisors of \(m\).
The resulting \(Z\) reduces to \(Z_0\) and \(V\) to
\((x_*(x_*+f))^{-1}\) modulo the local part of \(m\).
These residues are rational integers modulo the respective
prime powers, the same at every conjugate. Consequently
both witnesses and all their conjugates lie in
\(\Z[S^{-1}]+m A_K\), by the Chinese remainder theorem.
All auxiliary prime additions are unchanged.

For the last assertion of the theorem, use the integer
version of Theorem~\ref{th:fields89} on rational integer
inputs to a program printing zero precisely at members of
an undecidable computably enumerable set. For the given
order choose the padded program index using \(m\) with
\(m\mathcal O_F\subseteq\mathcal A\). At an integral input
its integer tag gives an integral \(t\). The only requests
contributing to this code also have this \(t\), since
an integer is fixed by every conjugation. Each affirmative
input has exactly \(d\) ordered witness pairs even over
the order localisation, since all lie in
\(\Z[S^{-1}]+m A_K\subseteq\mathcal A[S^{-1}]\).
A negative one has none even over \(A_L\). Taking just one
variable is decidable by factorisation over the field.
\end{proof}

\begin{example}\label{ex:uniform89}
Take \(K=\Q\), \(h=3,\ w=7\). The degree-three subfield of
\(\Q(\zeta_7)\) has three real embeddings. The construction
gives one rational set \(S\) for which every quadratic
equation is decidable over the localised order
\(\Z[2\sqrt{-1}][S^{-1}]\) as well as over both designated
rings. Indeed in the first ring the coefficient of
\(\sqrt{-1}\) must vanish modulo two, since two is not
inverted. Modulo \(2\Z[\sqrt{-1}]\) the four residues
\(0,1,\sqrt{-1},1+\sqrt{-1}\) reduce the order test to
the first two. In the designated cyclic cubic field
the integer inputs in the preceding proof have one
witness pair when accepted. The count on arbitrary
algebraic inputs there uses the four witnesses of
Corollary~\ref{cor:fields89}.
\end{example}

The universal quantifier over fields in this theorem
concerns the quadratic decision algorithm. The cubic
counting result uses the chosen \(K,L\). In particular
taking \(K=\Q\) still gives infinitely many inverted
primes, and does not settle the equation problem with
three or four ordinary integer unknowns.

\begin{corollary}\label{cor:chain89}
Use \(S,K,L\) from Theorem~\ref{th:uniform89}. For every
ring \(A_K\subseteq B\subseteq A_L\) put \(F=\operatorname{Frac}(B)\)
and \(r=[F:K]\). All quadratic equations over \(B\)
are decidable and the least degree and number of variables
for undecidability are three and two. Every computably
enumerable predicate on tuples of \(B\) has a single-fold
representation with \(r+1\) witnesses and coefficients in
\(B\). Exact output counts are possible as well.
\end{corollary}
\begin{proof}
The \(\Q\)-span of \(B\) is a finite-dimensional domain,
hence the field \(F\). Clear denominators on a basis from
\(B\) to see that \(\mathcal A=B\cap\mathcal O_F\) has
full rank. Since \(A_\Q\subseteq B\subseteq A_F\),
clearing just the inverted rational primes gives
\(B=\mathcal A[S^{-1}]\). This proves the decision and
minimality assertions. No algorithm for extracting
\(\mathcal A\) from an unspecified subring is required.

The group of \(L/K\) identifies with the cyclic group of
\(E/\Q\). Thus \(F=KE'\) for the degree \(r\) subfield
\(E'\) of \(E\). Use the relative integral basis
\(1,\omega_2,\ldots,\omega_r\) from the coprime
discriminant argument in Corollary~\ref{cor:fields89}.
Choose \(m\ge1\) with \(m\mathcal O_F\subseteq\mathcal A\).
Pair the input into \(c\in B\), and pass
\[
         m c-\sum_{j=2}^r(m\omega_j)v_j,\quad
                              v_2,\ldots,v_r
\]
to Theorem~\ref{th:fields89}(i). Now all coefficients are
in \(B\). The arguments must lie in \(A_K\), forcing the
unique relative coordinates of \(c\) as before since
\(A_F\cap K=A_K\). The first argument is \(m\) times
the first coordinate, so divide it by \(m\) in the program. The relative coordinates themselves
lie in \(A_K\subseteq B\). Membership in \(B\) is decidable
from the order, so the program can search the paired tuples
in \(B\) and run the original computation. The two remaining
witnesses also belong to \(A_K\), proving the count.
\end{proof}

\begin{example}\label{ex:seven89}
Take \(K=\Q,\ w=7,\ h=6\). For a single \(S\) the
quadratic subfield \(\Q(\sqrt{-7})\) and the real cubic
subfield \(\Q(\zeta_7+\zeta_7^{-1})\) of \(L=\Q(\zeta_7)\)
give respectively \(2+1=3\) and \(3+1=4\) witnesses.
This holds for every localised order in the two subfields.
For example the quadratic order with basis
\(1,1+\sqrt{-7}\) uses \(m=2\) and
\(\omega_2=(1+\sqrt{-7})/2\). The first two arguments
above for \(c=3+2\omega_2\) are \(6,2\). Indeed
\(2c-(1+\sqrt{-7})\cdot2=6\).
For integer inputs alone the two-witness cubic already
works on every ring between \(A_\Q\) and \(A_L\).
\end{example}

\section[Rational supports beyond normal fields]{Cubic counting with rational denominators beyond normal fields}
\label{sec:fields90}

We extend the cubic of Theorem~\ref{th:fields89} to a class of
nonnormal fields. The main issue is that a prime of residue
degree one can have several companions of higher degree over
the same rational prime. To recover the multiplicative expressions
needed in Lemma~\ref{lem:conjugates89} we shall group the primes
in a normal closure. We also use prime values on a fractional
ideal. This allows us to prescribe a Frobenius condition even
when the required primes have nontrivial ideal class.

Let \(\Q\subseteq K\subseteq L\subseteq N\) be number fields
with \(N/\Q\) Galois. Write
\[
 G=\operatorname{Gal}(N/\Q),\qquad H=\operatorname{Gal}(N/K),
 \qquad J=\operatorname{Gal}(N/L).
\]
The condition we use is that there exists \(u\in H\) such that
\begin{equation}\label{eq:orbit90}
 Jg\langle\delta\rangle=HgH
 \quad\text{for every }g\in G\text{ and every }\delta\in u[H,H].
\end{equation}
For \(L=K\) this says that right multiplication by \(\delta\)
is transitive on each \(H\)-orbit in \(H\backslash G\).
In particular it holds whenever \(H\) is cyclic, by taking a
generator. For general \(L\) the equality at \(g=1\) implies
\(J\langle\delta\rangle=H\).

\begin{theorem}\label{th:fields90}
Assume \eqref{eq:orbit90}. For every computable nondecreasing
unbounded \(b\colon\mathbb N\to\mathbb N\) there is an infinite
recursive set \(S\) of rational primes with
\[
 \#(S\cap[1,X])\le b(X),\qquad
 \sum_{p\in S}p^{-\epsilon}<\infty\quad(\epsilon>0).
\]
Write \(A_F=\mathcal O_F[S^{-1}]\).
There is a single integer polynomial \(P(t,Z,V)\), cubic in
the two witnesses and linear in \(V\), with the following
properties on every ring \(A_K\subseteq B\subseteq A_L\).
For every program \(i\) and arity \(r\ge1\) one can compute
an input polynomial \(I_{i,r}\) over \(\mathcal O_K\) such that
\[
 \#\{(Z,V)\in B^2:P(I_{i,r}(\mathbf t),Z,V)=0\}
   =\begin{cases}
      \#W_i(\mathbf t)& \mathbf t\in A_K^r,\\
      0 & \mathbf t\in B^r\setminus A_K^r.
     \end{cases}
\]
Here \(W_i\) is the set of distinct natural number outputs as in
Theorem~\ref{th:fields89}. Both witnesses belong to \(A_K\).
With an integer input polynomial the count on \(A_K^r\)
can instead be prescribed as
\(\sum_{\tau\in\operatorname{Aut}_{\Q} K}\#W_i(\tau\mathbf t)\),
again with zero outside \(A_K^r\).
The polynomials can be chosen independently of \(b\).
Each fibre at \(t\in A_L\) is an affine line with two distinct
\(L\)-rational points removed.
\end{theorem}

In particular every nonnormal cubic field admits the exact
two-witness count with integer coefficients throughout.
Its normal closure has group \(S_3\), the point stabiliser
has order two and the field has trivial automorphism group.
The selected rational primes have degrees \(1,2\) in this field.
The construction inverts both primes.

\subsection{Prescribing the degree-one primes}

Put \(n=[N:\Q]\), \(d=[K:\Q]\), and
\(M=N^{[H,H]}\). Choose an integer \(c\ge1\) such that the
modulus of \(c\mathcal O_K\) together with all real places
is divisible by the conductor of \(M/K\). One may use the
absolute norm of the relative discriminant of \(M/K\) by
the conductor--discriminant formula. We use ray reciprocity
with arithmetic Frobenius~\cite{MilneCFT,CohenStevenhagen}.

Use Theorem~\ref{th:cyclopair87} with bound \(n\), taking the
outer exponent to be a sufficiently high power of a prime
\(l>\max(3,n+1)\) unramified in \(N\) and prime to \(c\).
As in Section~\ref{sec:fields89} take
\[
 G_0(X)=\prod_{j=1}^{n+1}\Phi_l(jX),\qquad
 q\nmid 6lcG_0(1)G_0'(1)
\]
with \(q\) an unramified rational prime. Choose a rational
prime \(r_0\nmid 6lcq\) and a prime of \(N\) over it with
Frobenius \(u\), requiring also that \(r_0\) be primitive
modulo \(l\). Chebotarev gives this choice, since
\(\Q(\zeta_l)\cap N=\Q\) by total ramification.
The prime below it in \(K\), denoted by \(\mathfrak r\),
has degree one because \(u\in H\). Set
\[
 \mathfrak a=\mathfrak r^{-1},\qquad
 \Delta=2^{a+1}3lqc ,
\]
where \(a\) is large enough for the pairing, the height bound
below and the inequalities
\(a\ge\nu_2(r_0^j-1)\) for \(1\le j\le n\).

Suppose that \(\pi\in\mathfrak a\) is totally positive,
\(\pi\equiv1\bmod\Delta\mathcal O_{K,v}\) at all \(v\mid\Delta\),
and \(\pi\mathfrak r\) is a prime of rational prime norm
\(p\) outside a fixed finite set including all ramified primes
of \(N\) and all divisors of \(r_0\Delta\).
The two ideals \(\pi\mathfrak r,\mathfrak r\) have the same
ray class, so the Frobenius in \(N/K\) at any prime above
\(\pi\mathfrak r\) belongs to \(u[H,H]\). It is the absolute
Frobenius too, by residue degree one. Also
\[
 p=r_0 N_{K/\Q}(\pi)\equiv r_0\bmod\Delta.
\]
Indeed the norm is computed on an integral local basis at
each rational prime dividing \(\Delta\), and total positivity
fixes its sign. Thus every residue degree \(j\le n\) satisfies
\[
 \nu_2(p^j-1)\le a,\qquad p^j\not\equiv0,1\bmod l.
\]
In particular the pairing is injective over \(A_N\) for
every support assembled from such primes.

\subsection{A block in a fixed fractional ideal}

Choose \(D\) to be an even multiple of the order of the ray
class group of \(K\) for \(\Delta\) and all real places.
Use the polynomials
\[
 \begin{gathered}
 g(t)=G_0(1+qt),\qquad f(t)=\Delta g(t)^{3D},\\
 x=1+f(t)^{b_0}(1+qZ),\quad y=x+f(t),\quad P(t,Z,V)=Vxy-1 .
 \end{gathered}
\]
All height and injectivity arguments of
Section~\ref{sec:fields89} apply over \(N\). Indeed they only
use the absence of primitive \(l\)-th roots in the field and
the selected residue fields, the choice of \(q\), and the
size of \(\Delta\). Exclude \(p\le n+1\) throughout.
In particular \(f\) is injective on \(A_N\), its nonzero
values have no positive order above the support, and, with
absolute logarithmic height \(h\),
\[
 M(t)=n^{-1}\log N^+(f(t))\ge1+6h(t),\qquad
 h(f(t))\le C_1 M(t).
\]
Here \(N^+\) denotes the norm of the positive divisor in \(N\).
Take \(a\) large enough for the first bound before choosing
\(D\), as in that section. Choose \(b_0>2C_1+14\) large enough
to exclude solutions at empty support, by
\eqref{eq:large88}--\eqref{eq:mass88}. Those estimates give
effective finite lists over any finite support, hence also
over \(L\) by restriction. Lemma~\ref{lem:ratio88} gives
\(h(x),h(y),h(y/x),h(t)\le X^{o(1)}\) at solutions for a
bounded number of primes of norms \(O(X^{O(1)})\).

Given a finite current support \(T\) and
\(t\in\mathcal O_K[T^{-1}]\), write \(f(t)=a_0/d_0\) with
coprime integral numerator and denominator in \(K\).
Indeed the denominator ideal is a \(3D\)-th power prime to
\(\Delta\), hence has a totally positive generator \(d_0\)
congruent to one modulo \(\Delta\). Thus \(a_0\equiv0\bmod\Delta\)
and \(a_0\) too is totally positive. Seek \(Q,A\in\mathfrak a\)
for which the three forms
\[
                       Q,\quad A,\quad d_0 A+a_0 Q
\]
satisfy the conditions on \(\pi\) above, with distinct
rational primes \(p\) outside \(T\). For each prescribed
place \(v\) off \(T\) dividing \(qf(t)^{b_0}\) require \(Q\)
to generate \(\mathfrak a_v\) and
\[
       A-(1+f(t)^{b_0})Q\in q f(t)^{b_0}\mathfrak a_v .
\]
At places above \(\Delta\) fix \(Q\equiv1\bmod\Delta\).
All three forms are then one modulo \(\Delta\).
Elsewhere at prescribed places the three forms generate
\(\mathfrak a_v\), since \(d_0\) is a unit and \(a_0\) vanishes
in the residue field. This includes the possibility
\(v=\mathfrak r\). At unprescribed places divide the
variables by a local generator of \(\mathfrak a_v\). Taking
the first variable to be one, choose the second nonzero
and avoid at most one further value, since \(a_0,d_0\)
are coprime and all dyadic places were prescribed.

Fix a permissible class of \(Q\) to the needed precision at
every prescribed place, then the indicated class of \(A\).
The prime count \eqref{eq:countprimes88} applies with target
lattice \(\mathfrak a\) by Kai's fractional ideal version
\cite[Theorem~12.1 and Remarks~12.2--12.3]{Kai88}.
The forms are pairwise independent over \(K\), and fixing
the congruences restricts each variable to a full lattice
coset. Use the same box near \(Q=1,A=2\) dilated by \(X\),
since \(f(t)\ne-2\) by reduction at \(q\).
The norms to compare are those of the ideals
\(\pi\mathfrak r\), all comparable to \(X^d\). Equal norms
and proper prime powers have the same negligible costs as
in \eqref{eq:countprimes88}, since the fractional ideal
is fixed. Thus we have \(\gg X^{2d}/(\log X)^3\) pairs.
Adjoin all three rational primes to obtain \(T'\).
The intended solution has
\[
             x_0=A/Q,\qquad z_0=1+f(t)Q/A .
\]
The common factor \(\mathfrak a\) cancels in the ratios.
Both \(x_0\) and \(x_0z_0=(d_0 A+a_0 Q)/(d_0 Q)\) are units
in \(\mathcal O_K[(T')^{-1}]\), and the prescribed congruences
give \(Z\) in the same ring.

\subsection{Grouping the conjugate divisors}

Fix one of the three values \(\pi\) and a prime
\(\mathfrak P\) of \(N\) over \(\pi\mathfrak r\).
Write \(D_{\pi}=\langle\delta\rangle\) for its decomposition
group over \(\Q\). It lies in \(H\), with
\(\delta\in u[H,H]\), as proved above.
The primes over \(p\) are indexed by \(G/D_{\pi}\).
For an embedding of \(K\) corresponding to \(gH\in G/H\),
the divisor of \(g\pi\) over \(p\) consists precisely of
\begin{equation}\label{eq:blocks90}
                \{gh\mathfrak P:h\in H\},
\end{equation}
each prime occurring once. This follows by extending the
ideal \(\pi\mathfrak r\) to \(N\) and using unramifiedness.
These sets are pairwise disjoint as \(gH\) varies and
exhaust all the primes over \(p\).

The orders of any nonzero element of \(L\) are constant
on \(J\)-orbits of primes. The orbit of \(g\mathfrak P\)
corresponds to \(JgD_{\pi}/D_{\pi}\). By \eqref{eq:orbit90}
it contains the entire set \eqref{eq:blocks90}.
Thus every \(T'\)-unit in \(L\), viewed in \(N\), is a
product of integral powers of the \(3d\) embedded forms
times a unit of \(N\) supported over \(T\cup\{r_0\}\).
Indeed use the common order on each set as its exponent.
The extra support at \(r_0\) accounts for the negative
divisors of the forms. No principality assumption on the
individual new primes in \(N\) is needed.

Let \(x',z'=y'/x'\) come from any solution over the new
localisation of \(L\). Their orders at the new primes are
\(X^{o(1)}\) in absolute value, by the height bound.
Each form has height \(O(\log X)\), so after division by
the products just found, the remaining factors have heights
\(X^{o(1)}\) in a fixed finitely generated unit group.
This leaves \(X^{o(1)}\) possible pairs of multiplicative
expressions, including all scalar factors, by the logarithmic
unit lattice.

Use the \(2d\) variables \(Q_\sigma=\sigma Q,A_\sigma=\sigma A\)
over \(N\) indexed by embeddings \(\sigma:K\to N\).
They are independent linear coordinates by separability,
also when taken in a basis of \(\mathfrak a\).
The necessary cube condition
\(x'(z'-1)/\Delta=g(t')^{3D}\) therefore permits exactly
the sieve in Lemma~\ref{lem:conjugates89}, with auxiliary
primes split in \(N(\sqrt{-3})\). In that proof the group
index only lists the independent pairs of linear coordinates.
The scalar factors here lie in \(N\) with the same height
bound, and we discard also primes dividing the fixed
denominators of the basis. The loss for nonconstant
expressions outside the six alternatives is
\(O(X^{2d-1/5+o(1)})\).

A constant expression for \(z'\) has all new exponents zero
by unique factorisation of the distinct linear forms.
In this case \(z'\) is an actual old \(T\)-unit as its
orders at the new primes vanish and \(r_0\notin T'\).
Exclude new primes under any positive divisor of such a
\(z'-1\) for \(z'\ne1\), at cost \(O(X^{2d-1+o(1)})\) pairs
by the height bound and the norm polynomial grid estimate.
Now \eqref{eq:mass88} only involves the old places in its
sum. Together with \eqref{eq:large88} this bounds \(h(z')\),
then \(h(t')\), independently of \(X\). The resulting
finite list includes no new solution for large \(X\).

In the six alternatives, \(z'\) is a permutation of
\(0,1,\infty\) applied to \(\sigma z_0\) for a single
embedding \(\sigma\). Reduction at \(q\) leaves only
\(\sigma z_0\) and \(1/\sigma z_0\), since the quotients
are one there. The latter would give
\(f(t')/f(\sigma t)=-x'/(\sigma x_0\,\sigma z_0)\equiv-1\bmod q\),
contrary to the ratio congruence of Section~\ref{sec:fields89}.
For the former, \(\lambda=x'/\sigma x_0=f(t')/f(\sigma t)\)
is a \(T'\)-unit in \(N\). Both \(f\)-values have positive
divisor supported outside \(T'\), so these divisors coincide.
If \(\lambda\ne1\), divisibility of both \(x'-1\) and
\(\sigma x_0-1\) gives
\[
 b_0 M(\sigma t)\le h(\lambda-1)
                \le 2C_1 M(\sigma t)+\log 2 .
\]
Consequently \(\lambda=1\), \(x'=\sigma x_0\) and
\(t'=\sigma t\) by injectivity on the localisation of \(N\).

It remains to identify the embeddings that can occur in
\(L\). The stabiliser in \(G\) of \(x_0\) is exactly \(H\). Indeed its denominator over the rational prime associated to \(Q\)
is one block \eqref{eq:blocks90}, whose translates are
disjoint. If \(\sigma\) comes from \(gH\) and
\(\sigma x_0\in L\), then \(JgH=gH\). For the decomposition
group belonging to \(Q\) this gives
\[
             HgH=JgD_Q\subseteq JgH=gH .
\]
Thus \(g\) normalises \(H\) and \(\sigma\) is an automorphism
of \(K\). Conversely each such automorphism gives a solution
in the new localisation of \(K\). These triples are distinct
by the stabiliser calculation, and each is new.

\begin{proof}[Completion of the proof of Theorem~\ref{th:fields90}]
The two negligible losses are smaller than the count from
Kai's theorem. At each request search for a block by comparing
the exact finite lists in \(L\) before and after the addition,
accepting precisely the increase by the automorphism orbit
just described. The search terminates. Apply the schedule of
Theorem~\ref{th:fields89} over \(K\), with
\(\operatorname{Aut}_{\Q}K\) in place of its Galois group.
In particular the two tags use, respectively, a fixed
integral primitive element of \(K\) and no such element.
Injectivity of the pairing on \(A_N\) forces the first tag
to use only the identity automorphism. The second adds the
counts over all automorphisms, with the multiplicities at
fixed inputs retained. In either case all arguments decoded
from an accepted input lie in \(A_K\). Every eventual
solution occurs at a finite stage, and the same cutoffs
give recursiveness and both sparsity bounds.
Finally \(x/f(t)\) gives the asserted fibre isomorphism.
\end{proof}

\subsection{Examples and scope}

For \(L=K\) the cyclic stabiliser criterion includes all
fields with dihedral normal closure in which \(K\) is
fixed by a reflection. It includes the nonnormal quartic
fields with groups \(D_4\) and \(A_4\) in their actions
on four letters. It also gives examples of arbitrarily
large degree without inert rational primes. Take the
compositum of a nonnormal cubic field with a Galois
extension of degree \(2^j\), \(j\ge2\), linearly disjoint
from the cubic normal closure. One may use independent
quadratic fields ramified at distinct new odd primes.
The point stabiliser is still cyclic of order two.
For the elementary abelian choice every element of the
full Galois group has order at most six, which rules
out a cycle of length \(3\cdot 2^j\).

There is also a family with new inputs over \(L\).
Suppose \(K\) satisfies \eqref{eq:orbit90} with \(L=K\)
in \(N_0\). Let \(h\ge1\) be coprime to all the sizes of
the \(H_0=\operatorname{Gal}(N_0/K)\)-orbits on
\(H_0\backslash\operatorname{Gal}(N_0/\Q)\).
Let \(E\) be cyclic of degree \(h\) and of discriminant
coprime to that of \(N_0\). For \(L=KE,\ N=N_0E\),
the conclusion of Theorem~\ref{th:fields90} holds, and
\(h+1\) witnesses suffice to count arbitrary program outputs
on \(A_L\) with coefficients in \(\mathcal O_L\).
Indeed the Galois group is the direct product, since the
intersection is unramified at every finite prime of \(\Q\).
Now \(H=H_0\times\operatorname{Gal}(E/\Q)\) and
\(J=H_0\times1\). Take the old element in the first factor
and a generator in the second. On each old orbit times
the second factor, right multiplication is transitive by
coprimality, also after multiplying by any commutator.
This is \eqref{eq:orbit90}. The integral basis and coordinate
argument of Corollary~\ref{cor:fields89} gives the count.
For example one may take \(h=3\) over a nonnormal cubic
field, or \(h=2\) over a quartic field with group \(A_4\).

The condition tests the entire coset in the abelianisation.
In the natural action of \(S_4\) one has \(H=S_3\).
The identity coset of its commutator subgroup contains the
identity and the other coset consists of transpositions.
Neither works on the suborbit of size three. The argument
therefore leaves out quartic fields with group \(S_4\).
It also leaves the support sparse and allows denominators
in both witnesses.

\subsection{Counts on every order and decision below the cubic}

\begin{corollary}\label{cor:orders90}
In Theorem~\ref{th:fields90} one may impose all the following
requirements on the same \(S\) and \(P\).
\begin{enumerate}
\item For every order \(\mathcal C\) in \(K\) put
\(C=\mathcal C[S^{-1}]\). The first count of the theorem
holds with \(C\) replacing \(A_K\), including rejection
outside \(C^r\), on every \(C\subseteq B\subseteq A_L\).
The input polynomial has coefficients in \(\mathcal C\)
and all witnesses lie in \(C\). If \(K\) has trivial automorphism
group, one can use integer coefficients throughout.
\item For every \(K\subseteq F\subseteq L\) and order
\(\mathcal B\) in \(F\), arbitrary program output counts
on \(\mathcal B[S^{-1}]\) can be represented with
\([F:K]+1\) witnesses and coefficients in \(\mathcal B\).
The least degree and number of unknowns for undecidability
over this ring are three and two, attained together with
integer coefficients.
\item Quadratic equations in any number of variables over
localised orders in every number field are decidable
uniformly, as in Theorem~\ref{th:uniform89}.
\end{enumerate}
\end{corollary}

\begin{proof}
First refine the tags and congruences. Enumerate all
orders \(\mathcal C\) by integral bases and take \(m\ge1\)
with \(m\mathcal O_K\subseteq\mathcal C\). Use a new
tag for each order and program with the integral primitive
element multiplied by \(m\), using zero in its place if the
automorphism group is trivial. Process requests on tuples
in \(\mathcal C[T^{-1}]\) at the current stage \(T\).
Their codes \(t\) belong to this same ring. Every tuple
from \(C\) is eventually eligible. This schedule does not
need a membership test in the final support during
construction.

At each rational \(p\mid m\) outside \(T\), work in
\(\mathcal C\otimes\Z_p\). Choose an element \(Z_*\) there
such that
\[
       x_*=1+f(t)^{b_0}(1+qZ_*),\qquad x_*+f(t)
\]
are both units. In each residue field of this semilocal
ring they are one when \(f(t)\) vanishes. Otherwise
\(p\nmid6q\), and there are at most two forbidden residues.
The Chinese remainder theorem gives the choice. At every
place \(v\) of \(K\) over \(p\) now require \(Q\) to generate
\(\mathfrak a_v\) and
\[
           A-x_* Q\in m q f(t)^{b_0}\mathfrak a_v .
\]
This refines all earlier requirements. The three forms
generate the local fractional ideal since \(d_0\) is a unit
and the third ratio reduces to \(d_0(x_*+f(t))\).
At \(v\mid\Delta\) we still have \(Q\equiv1\bmod\Delta\)
and both other forms have this same residue. Take all new
primes larger than the prime divisors of \(m\).
Thus the same prime count and exclusions apply. The resulting
\(Z,V\) agree with \(Z_*,(x_*(x_*+f(t)))^{-1}\) modulo
\(m(\mathcal O_K\otimes\Z_p)\), so they belong to
\(\mathcal C\otimes\Z_p\). At every other noninverted prime
the order is already maximal. This places both witnesses
in the localised order. Only the identity automorphism
contributes at this tag. This proves the first assertion.

For the integer tags allow an ignored positive integer \(m\)
in the program index. Whenever \(t\in\Z\), impose the same
refinement with \(Z_*\) chosen in \(\Z_p\). Then all
automorphic images of both witnesses lie in
\(\Z[S^{-1}]+m A_K\). As in Theorem~\ref{th:uniform89},
use integer inputs and an undecidable computably enumerable
predicate with one output at a positive instance.
For \(m\mathcal O_F\subseteq\mathcal B\) each accepted
instance has exactly \(\#\operatorname{Aut}_{\Q}K\) ordered
witness pairs in \(\mathcal B[S^{-1}]\). A contributing
request must have the same integral code because that
code is fixed by every automorphism.

To handle arbitrary inputs put \(s=[F:K]\) and
\(\mathcal C=\mathcal B\cap K\), an order in \(K\).
Choose a \(K\)-basis \(1,\omega_2,\ldots,\omega_s\)
of \(F\) inside \(\mathcal B\). There is a positive integer
\(a_*\) such that multiplying by \(a_*\) sends the coordinates
of all elements of \(\mathcal B\) into \(\mathcal C\).
Indeed clear denominators in a basis of \(\mathcal C\)
for the finitely many coordinates of an integral basis of
\(\mathcal B\). The same inclusion holds upon localisation.
Pair the original tuple into \(b_*\in\mathcal B[S^{-1}]\).
Use the first assertion on the arguments
\[
             a_*b_*-\sum_{j=2}^s\omega_j v_j,\quad
                                v_2,\ldots,v_s .
\]
Requiring all arguments to lie in \(C\) forces them to be
the unique coordinates of \(a_*b_*\). Conversely those
coordinates are admissible. The program reconstructs \(b_*\),
finds the unique tuple by enumerating the localised order,
then runs the requested computation. The support is fixed
and recursive for this conversion. This uses \(s-1\)
coordinate witnesses and two cubic witnesses. Neither a
relative integral basis nor the inclusion of \(A_K\) in
the order localisation is required.

Finally implement the auxiliary prime steps of
Theorem~\ref{th:uniform89}. Use the normal closure over
\(\Q\) of the compositum of \(N\) with the narrow ray field
of \(K\) for \(\Delta\). Take the union of rational Frobenius
classes having a representative that fixes \(K\) and acts
on that ray field by the class of \(\mathfrak r\).
After omitting ramified primes this is precisely the
condition that there is a degree-one prime of \(K\) of
that ray class. Indeed a decomposition group fixes \(K\)
exactly when the corresponding prime of \(K\) has degree
one. We require the condition at one choice of prime above
the rational prime. All our prime blocks satisfy it.

For an auxiliary prime in this class or any compatible
refinement, write the selected prime as \(\pi\mathfrak r\)
with \(\pi\in\mathfrak a\) totally positive and one modulo
\(\Delta\). The candidate count in \([X^d,2X^d]\) is
\(\gg X^d/\log X\) by Chebotarev, with the generators
balanced in a box of side \(O(X)\) by narrow ray units.
By \eqref{eq:blocks90} each candidate unit over the enlarged
support in \(L\) is a monomial in the \(d\) embedded values
of \(\pi\) times a scalar unit supported above
\(T\cup\{r_0\}\) in \(N\). Thus the one-prime argument
in Theorem~\ref{th:uniform89} works in these \(d\)
independent coordinates. A nonconstant quotient gives
a simple zero of the quotient minus one on varying a
coordinate with nonzero exponent, so the cube sieve costs
\(O(X^{d-1/5+o(1)})\) candidates. A constant quotient is
again an old unit and has the same negligible exclusions
as above. We can therefore adjoin auxiliary primes with
no new solutions, preserving every count. Visit all
compatible refinements as in that theorem, still using
the prescribed cutoffs. Its rational Frobenius test and
Proposition~\ref{prop:quad89} give the uniform quadratic
decision, including the finite residue tests for orders.
Univariate equations are decidable by factorisation and
ring membership. This finishes the minimality assertion.
\end{proof}

\paragraph{Finite checks.}
The script \path{verification90/fields90.py} enumerates
double cosets for the actions of \(S_3,D_4,A_4,S_4\)
and for four further actions. For instance \(D_4\wr C_2\)
on two blocks of size four has a nonabelian stabiliser
of order sixteen, with subdegrees \(1,1,2,4\). Exactly
one commutator coset passes \eqref{eq:orbit90}.
For a separate ideal calculation take \(\alpha^3=2\),
\(K=\Q(\alpha)\), \(\mathfrak r=(5,\alpha-3)\) and
\[
 Q=(107+204\alpha-102\alpha^2)/5,\qquad
 A=(923-714\alpha+102\alpha^2)/5 .
\]
The three values \(Q,A,A+102Q\) belong to
\(\mathfrak r^{-1}\) and are one modulo \(102\) locally
at its prime divisors. After multiplication by
\(\mathfrak r\) their principal fractional ideals have
prime norms \(1092731,18636323,1128555728501\),
respectively. Each rational prime has degrees \(1,2\).
This checks the cancellation of the common ideal at a
small distance. It does not impose the height parameters
of the infinite construction.

\section[A single Frobenius element suffices]{A Fourier estimate for prime elements with a Frobenius condition}
\label{sec:fourier90}

The full coset in \eqref{eq:orbit90} came from prescribing a
ray class. The three prime forms used there satisfy a single
linear relation. For this configuration one can retain a
positive proportion by prescribing the cyclic subgroup of
Frobenius up to conjugation. We prove the required estimate
from Kai's results on prime elements~\cite{Kai88}. We shall
use Chebotarev only with each modulus fixed.

\begin{theorem}\label{th:single90}
Theorem~\ref{th:fields90} and Corollary~\ref{cor:orders90}
hold under the weaker hypothesis
\begin{equation}\label{eq:single90}
  \text{there exists }\delta\in H\text{ such that }
                Jg\langle\delta\rangle=HgH
                           \quad\text{for every }g\in G .
\end{equation}
In particular this gives the two-witness cubic count for
all fields of degree \(d\ge3\) whose normal closure acts as
\(S_d\) on the embeddings, including the \(S_4\) quartic
fields. It also applies to the natural action of \(A_d\)
for even \(d\ge4\). In these examples one can use integer
coefficients for exact counts on every localised order.
\end{theorem}

\subsection{The Fourier estimate}

Let \(N/K\) be a fixed finite Galois extension with group
\(H\), \(d=[K:\Q]\), and let \(\mathfrak r\) be a nonzero
integral ideal of \(K\). Put \(\mathfrak a=\mathfrak r^{-1}\).
Identify \(\mathfrak a\) with \(\Z^d\) in a fixed basis.
By a positive box we mean a bounded box of positive volume
in \(K_\infty=K\otimes_\Q\mathbb R\) whose closure is away
from zero in each archimedean coordinate and is positive at
each real place. Write \(e(v)=\exp(2\pi\mathrm i v)\).

Fix a modulus \(\mathfrak m\) with all real places,
whose ray field contains \(M=N^{[H,H]}\).
Use the finite part in lattice congruences.
Let \(\mathcal R\) be a residue class modulo
\(\mathfrak m\mathfrak a\) in \(\mathfrak a\), generating
locally at the primes of \(\mathfrak m\). For totally
positive \(\pi\in\mathcal R\) the ideals
\(\pi\mathfrak r\) have one narrow ray class. Denote
its image in \(H/[H,H]\) by \(\bar u\).
Let \(\mathcal D\subseteq H\) be conjugation invariant
and depend only on the cyclic subgroup generated by an
element. Set
\[
  \rho=\frac{\#\{v\in\mathcal D:v[H,H]=\bar u\}}{\#[H,H]},
  \qquad \varphi(v)=1_{\mathcal D}(v)-\rho.
\]
For \(\pi\mathfrak r=\mathfrak p\) an unramified prime of
absolute degree one put
\[
       B(\pi)=\varphi(\operatorname{Frob}_{\mathfrak p})
                         \log N\mathfrak p ,
\]
and put \(B(\pi)=0\) otherwise.

\begin{lemma}\label{lem:fourier90}
For every fixed positive box \(\Omega\) and \(A>0\),
\[
 \sup_{\theta\in\mathbb R^d}
 \left|\sum_{\pi\in\mathcal R\cap X\Omega}
          B(\pi)e(\theta\cdot\pi)\right|
                  \ll_A X^d(\log X)^{-A}.
\]
All field, ideal and box data are fixed in this estimate.
\end{lemma}

\begin{proof}
We give the fixed-modulus computation first. It will also
identify the constants needed at the larger moduli in the
Fourier estimate.

\paragraph{Permutation characters and fixed congruences.}
For cyclic subgroups \(C\) up to conjugacy in \(H\), put
\(\chi_C(v)=\#(H/C)^v\). These characters span the functions
depending only on the conjugacy class of the generated
subgroup. Indeed evaluation on one generator per subgroup
gives a triangular matrix in order of subgroup size,
with nonzero diagonal. Write
\(\varphi=\sum_C c_C\chi_C\).
For \(E=N^C\), \(\chi_C(\operatorname{Frob}_{\mathfrak p})\)
counts the primes \(\mathfrak P\) of \(E\) of relative degree
one over \(\mathfrak p\).

For any fixed finer admissible residue class
\(\mathcal R'\subseteq\mathcal R\) with modulus
\(\mathfrak m'\) divisible by \(\mathfrak m\), the ray field
of \(\mathfrak m'\) intersects \(N\) in exactly \(M\).
It is abelian over \(K\) and contains \(M\).
Chebotarev in their compositum therefore gives weighted
mean zero for \(\varphi\) among prime ideals in that ray
class. More precisely their sum with weights
\(\varphi(\operatorname{Frob}_{\mathfrak p})\log N\mathfrak p\)
up to norm \(Y\) is \(o(Y)\). This follows by counting
the fibre over the chosen ray class, which projects
bijectively to the coset over \(\bar u\), then applying
partial summation. Omitting primes of higher absolute
degree costs \(O(Y^{1/2}\log^2 Y)\).

We explain why the same zero mean holds for generators
in arbitrary positive boxes. For a number field \(E\)
and a narrow modulus \(\mathfrak n\) let
\[
  T_E(\mathfrak n)=
     \{z\in E_\infty^\times:z>0\text{ at real places},
                         \ |N_{E/\Q}z|=1\}/U_E(\mathfrak n),
\]
where \(U_E(\mathfrak n)\) consists of the totally positive
units congruent to one. This is a compact torus by the
unit theorem. For prime ideals in any one narrow ray class,
fix an integral ideal \(\mathfrak b\) of that class coprime
to \(\mathfrak n\). Write \(\mathfrak P=z\mathfrak b\)
with \(z\) totally positive and one modulo \(\mathfrak n\).
The direction \(z/|N_{E/\Q}z|^{1/[E:\Q]}\) modulo the units
is Haar distributed, jointly with Lebesgue measure in the
norm variable, for primes weighted by \(\log N\mathfrak P\).
Here and below the norm variable is scaled by the upper
bound and can be restricted to any fixed compact interval
inside \((0,\infty)\).

For clarity, we derive this fixed-modulus version of Mitsui's
prime number theorem using the same model estimate as below.
Choose representatives in
a bounded fundamental region for the directions, using a
parallelepiped for the logarithms of the absolute values
after removing the common scale. Count all torsion
associates in the ray kernel with their common multiplicity.
In a fixed annulus a logarithmic cell with fixed angular
intervals has boundary of measure zero, so finite unions of
boxes approximate it from both sides. On the fixed generating
residue class in \(\mathfrak b^{-1}\) prime elements have
constant limiting density with logarithmic weights.
This assertion follows from Corollary~9.2 of
\cite{Kai88} and the elementary model average below.
Lebesgue measure on \(E_\infty^\times\) is a constant
times \(|N_{E/\Q}z|\) times multiplicative Haar measure.
Consequently in the positive component it splits as
Lebesgue measure in the norm times Haar measure in the
direction. The total density for each class is fixed by
the ordinary prime ideal count in that class.

For \(\chi_C\), partition the primes of \(E=N^C\) by narrow
ray classes modulo \(\mathfrak m'\mathcal O_E\) and all real
places. Their ideal norms have well-defined ray class in
\(K\) modulo \(\mathfrak m'\). For each class mapping to
the requested class in \(K\), fix \(\pi_0>0\) at the real
places with \(N_{E/K}\mathfrak b=\pi_0\mathfrak r\) and
\(\pi_0\in\mathcal R'\). The generators in \(\mathcal R'\)
of the norm ideal relative to \(\mathfrak r\) are then
\(\pi_0 N_{E/K}(z)\) times \(U_K(\mathfrak m')\).
The relative norm on the direction tori is surjective.
Indeed a positive norm-one element of \(K_\infty^\times\)
has a coordinatewise \([E:K]\)-th root in
\(K_\infty^\times\), chosen positive at real places. This has
absolute norm one in
\(E_\infty^\times\). Norms of the indicated ray units lie
in the ray kernel below. Thus the direction of the generator
in \(K\) is Haar distributed in every contributing class.
The primes omitted by restricting to absolute degree one
are again negligible. In any fixed scaled annulus the
number of representatives of a direction falling in a given
positive box is bounded and Riemann integrable in the norm
and direction, by lifting to a compact fundamental region.
It follows that the same archimedean factor multiplies every
\(\chi_C\) count. Their signed sum is zero in the limit by
the preceding Chebotarev computation.

In particular, for every fixed integer \(m\ge1\),
\(\mathbf b\in\Z^d\) and \(\xi\in\mathbb R^d\),
\begin{equation}\label{eq:fixed90}
 X^{-d}\sum_{\pi\in\mathcal R\cap X\Omega}
    B(\pi)e\big((\mathbf b/m+\xi/X)\cdot\pi\big)
                    \longrightarrow 0.
\end{equation}
Use the refinement by \(m\mathfrak m\) for the rational
phase. Nongenerating classes contribute only finitely many
prime ideals. The continuous factor follows by box
approximation. This argument gives an identity for each
fixed \(m,\mathbf b,\xi\), with no rate required.

\paragraph{Reduction to polynomial phases.}
For each permutation character use again \(E=N^C\),
write \(s=[E:K]\), \(j=sd\), \(Y=X^{1/s}\), and take
one fixed ideal \(\mathfrak b\) in each ordinary ideal
class of \(E\). Only classes with
\(N_{E/K}\mathfrak b=\lambda\mathfrak r\) for some
\(\lambda\in K^\times\) can contribute. Write
\(\mathfrak P=z\mathfrak b\) with \(z\in\mathfrak b^{-1}\).
Balance \(z\) using a half-open parallelepiped in the
logarithms of the normalised absolute values, counting all
torsion associates and dividing by the number of roots of
unity in \(E\). Since \(N\mathfrak P\asymp X^d\), every
archimedean absolute value of \(z\) is comparable to \(Y\).
The generators to be counted have the form
\[
              \pi=P_0(z)=\lambda v N_{E/K}(z),
                       \qquad v\in\mathcal O_K^\times .
\]
Only a fixed finite set of \(v\)'s is needed since all
absolute values of both \(\pi\) and \(N_{E/K}(z)\) are
comparable to \(X\). For each choice of the balanced
associate, each contributing \(\pi\) gives exactly one
such \(v\).

In fixed lattice coordinates \(P_0\) is a vector of
homogeneous rational polynomials of degree \(s\), taking
\(\mathfrak b^{-1}\) into \(\mathfrak a\) by the ideal
norm formula. The condition \(P_0(z)\in\mathcal R\)
is a fixed periodic indicator \(w(z)\).
The archimedean and balancing constraints give a fixed
bounded domain \(\mathcal B\) for \(z/Y\) with boundary
covered by finitely many Lipschitz charts. Indeed all
coordinates stay away from zero, the logarithmic walls
are smooth, and the relative norm is a submersion on
the invertible archimedean algebra, by surjectivity of
the relative trace. One can take a containing compact
annulus and use finite charts on each boundary face.
We use lattice coordinates for volume.

Thus the normalised sum is a fixed linear combination of
\begin{equation}\label{eq:normphase90}
 Y^{-j}\sum_{z\in Y\mathcal B}
       \Lambda_E^{\mathfrak b^{-1}}(z) w(z)
                                e(\theta\cdot P_0(z))
\end{equation}
up to \(O(X^{-d/2}\log^2 X)\).
Here the sum is over the lattice, and the weight is
the ideal von Mangoldt function of \(z\mathfrak b\).
Indeed proper prime powers and primes of higher absolute
degree have at most \(O(X^{d/2}\log X)\) possible ideals,
each with boundedly many balanced associates.
The finitely many ramified rational primes can be omitted
at the same cost.

\paragraph{Replacement by a periodic model.}
Put \(R=\log X\), \(Q_*=\exp(R^{1/8})\).
We can replace the weight in \eqref{eq:normphase90} by
\[
 \mathcal L(z)=
   \frac1{\operatorname{res}_{u=1}\zeta_E(u)}
       \prod_{p<Q_*}\frac{1-E_p(z)}{1-\delta_p}.
\]
Here \(E_p(z)\) indicates that \(z\mathfrak b\) has a prime
divisor over \(p\). This is periodic modulo \(p\) in lattice
coordinates, with mean
\(\delta_p=1-\prod_{\mathfrak p\mid p}(1-1/N\mathfrak p)
\le j/p\).
The replacement costs \(O_A(R^{-A})\) for every fixed \(A\),
uniformly in the phase. Indeed the cutoff is in the range
of \cite[Definition~5.1 and Corollary~9.2]{Kai88} for the
ambient box of radius comparable with \(Y\). Use a
norm-length compatible basis as there. The difference
of the weights restricted to a convex box has Gowers
norm of order \(s+1\) smaller than every fixed inverse
power of \(R\). This bounds correlation with the polynomial
phase by repeated Cauchy--Schwarz, since its \((s+1)\)-st
differences vanish. One may extend the weight by zero
to a cyclic box larger by a fixed factor depending on the
order. Every contributing cube then lifts to a lattice
cube, and the phase factors cancel in its product.
Expand the fixed periodic factor in linear
characters. Approximate \(\mathcal B\) by a grid of
mesh \(R^{-B}\) for fixed sufficiently large \(B\).
Boundary cells have total normalised mass
\(O((R^{-B}+1/Y)R^{O(1)})\) since the two weights are
bounded by \(R^{O(1)}\), by Mertens' estimate for the
product. Choose the exponent in the Gowers estimate
after \(B\) to cover the polynomial number of boxes.

In expanding \(\prod_{p<Q_*}(1-E_p)\), retain terms with at
most \(k=\lceil(\log R)^2\rceil\) distinct primes.
The omitted contribution to the normalised sum is
\(O_A(R^{-A})\) for every fixed \(A\), even with any
additional multiplier of modulus at most one.
Indeed the absolute error in the indicator is bounded by
the sum of the products of \(k+1\) distinct \(E_p\)'s,
by the Bonferroni inequalities. Each such product has mean
\(\prod\delta_p\) over its rational modulus \(D\) by the
Chinese remainder theorem. Since
\[
                  D\le Q_*^{k+1}\le\exp(R^{1/7})
\]
for large \(X\), its average on a containing box is at
most a fixed constant times this mean, by counting each
residue class. The sum of these means is at most
\((O_j(\log R))^{k+1}/(k+1)!\), which absorbs the factor
\(R^{O(1)}\) from the normalisation. The same argument
applies to complete periodic averages using any common
multiple of the periods. When the multiplier is bounded
by one these estimates are independent of its period.

\paragraph{Locating a large Fourier coefficient.}
If a normalised sum \eqref{eq:normphase90} has modulus
at least \(R^{-A}\), we claim that
\begin{equation}\label{eq:major90}
        \theta=\mathbf b/m+\xi/X,\qquad
        1\le m\le\exp(R^{1/4}),\qquad
        |\xi|\le\exp(R^{1/4})
\end{equation}
with \(\mathbf b\in\Z^d\).
After the two replacements there are at most
\(\exp(R^{1/7})\) terms, since their squarefree moduli
are distinct. Each has periodic factors modulo
\(D'=D D_0\) for a fixed period \(D_0\) of \(w\).
On each residue class divide the lattice in the new
coordinates into translates of
\([-U,U]^j\cap\Z^j\) with
\(U=\lfloor Y\exp(-R^{1/6})\rfloor\).
The cells meeting the boundary of \(Y\mathcal B\)
contribute in total at most
\(\exp(-R^{1/6}+O(R^{1/7}))\) after normalisation.
This follows by bounding their physical width by
\(O(D'U)\) and summing over the moduli.
The interior cells of each term have total normalised
volume \(O(1)\). Hence on some interior cube the average
of
\[
             e\big(\theta\cdot P_0(z_0+D'\mathbf h)\big),
                   \qquad \mathbf h\in[-U,U]^j\cap\Z^j,
\]
has modulus at least \(\exp(-2R^{1/6})\).

Use the quantitative polynomial equidistribution theorem
of Leng in the form \cite[Theorem~A.3]{Kai88}, for the
circle with step one, degree \(s\) and vertical character
of frequency one. The small-box alternative is excluded
as \(\log U\asymp R\). A nonzero horizontal character
is necessary since the vertical character is nontrivial.
It gives a positive integer \(q_0\le\exp(O(R^{1/6}))\)
such that every coefficient of total degree \(s\) in the
phase polynomial multiplied by \(q_0\) is within
\(\exp(O(R^{1/6}))U^{-s}\) of an integer in the binomial
basis. Passing to ordinary leading coefficients only
requires multiplying \(q_0\) by \(s!\).

The leading coefficient vectors of \(P_0\) span \(\Q^d\).
Otherwise some nonzero rational functional would vanish on
its image, contradicting the surjective differential of
the norm at one, followed by multiplication by
\(\lambda v\). Choose an invertible rational minor.
The leading coefficients after substitution have the
common factor \((D')^s\). Inverting that minor and clearing
its fixed denominators therefore gives an integer
\(m\le\exp(O(R^{1/6}))\) such that \(m\theta\) is within
\(\exp(O(R^{1/6}))/X\) of an integer vector, using
\(U^s=X\exp(-O(R^{1/6}))\).
This proves \eqref{eq:major90}.

\paragraph{The common main term.}
For \eqref{eq:major90} put
\[
    W(z)=w(z)e((\mathbf b/m)\cdot P_0(z)),\qquad
    I(\xi)=\int_{\mathcal B}e(\xi\cdot P_0(y))\,dy .
\]
The function \(W\) has rational period \(M_0\) at most
a fixed multiple of \(m\), by clearing the fixed denominators
of the vector polynomial. We can and do use the same
choice \(M_0=\mathrm{const}\cdot m\) independently of \(X\).
For each retained term, the period divides \(D M_0\).
On each residue class modulo \(D M_0\) use the Riemann sum
for the integral, since \(P_0(z)/X=P_0(z/Y)\).
After summing over all classes for this term the normalised
error is
\[
       O\big((1+|\xi|)D M_0/Y\big).
\]
Indeed the mesh is \(D M_0/Y\), the scaled boundary is
Lipschitz, and the integrand has Lipschitz constant
\(O(1+|\xi|)\). This error remains smaller than every
inverse power of \(R\) after summing over all retained
terms with the model normalisation. Restoring the product
in the complete averages by the preceding Bonferroni
bound, the answer is \(I(\xi)\) times the complete
average of \(\mathcal LW\), up to \(O_A(R^{-A})\).

In this average all normalised local factors for
\(p\nmid M_0\) can be removed by independence.
Insert also the missing normalised factors for
\(p\mid M_0,\ p\ge Q_*\). The error is
\(O_j(\log(2M_0)/Q_*)\). Indeed each factor
\((1-E_p)/(1-\delta_p)\) differs from one in mean
absolute value by \(2\delta_p\). The other factors have
mean one, are nonnegative and are independent of that
factor before multiplication by \(W\), which is bounded
by one. The resulting expression is
\begin{equation}\label{eq:limit90}
 \frac{I(\xi)}{\operatorname{res}_{u=1}\zeta_E(u)}
 \ \mathbb E_{z\bmod M_0}
     W(z)\prod_{p\mid M_0}\frac{1-E_p(z)}{1-\delta_p}.
\end{equation}
In particular the entire expression depends only on the
fixed data of this term and \((m,\mathbf b,\xi)\).

For each fixed \(m,\mathbf b,\xi\) the original signed
combination of \eqref{eq:limit90} is zero. Indeed take
the limit just computed for these fixed parameters and
apply \eqref{eq:fixed90}. This is an exact identity for
all \(m,\mathbf b,\xi\), so it can be used at the varying
parameters in \eqref{eq:major90}. Only the estimates in
the model calculation need to be uniform in that range.
This gives the required bound there. Outside that range
all the terms \eqref{eq:normphase90} satisfy the bound
by the preceding large coefficient argument.
\end{proof}

\subsection{Three prime values with the same Frobenius restriction}

\begin{proof}[Proof of Theorem~\ref{th:single90}]
Keep the notation and the construction of
Section~\ref{sec:fields90}. Put
\[
 \mathcal D=\{v\in H:Jg\langle v\rangle=HgH
                                     \text{ for every }g\in G\}.
\]
This set depends only on the generated subgroup and is
invariant under conjugation by \(H\). For the latter,
replace \(g\) by \(gh\) and multiply on the right by
\(h^{-1}\) for \(h\in H\).
Use \(u=\delta\) from \eqref{eq:single90} for the choice
of \(\mathfrak r\). For the class of \(\mathfrak r\)
modulo \(\Delta\) the density \(\rho\) in
Lemma~\ref{lem:fourier90} is at least \(1/\#[H,H]\).

We require the prime ideals from the three forms
\(Q,A,d_0 A+a_0 Q\) to have Frobenius in \(\mathcal D\)
over \(K\). Fix the local conditions and a sufficiently
small product of boxes about \(1,2\) as before.
Enclose all third values in another positive box after
scaling. On each of the three dilated boxes use logarithmic
prime weights in the fractional ideal \(\mathfrak a\),
supported at absolute degree one and restricted by the
corresponding congruences. The third weight can be restricted
just by the residue one modulo \(\Delta\) at places dividing
\(\Delta\), since the congruences on \(Q,A\) imply it.
If necessary split each of the finitely many congruence
conditions into classes modulo one ideal multiple of
\(\Delta\). Classes not generating locally can be dropped
for large \(X\). The Chebotarev proportion is unchanged
in each remaining positive class, since all associated
ideals have the same Artin image in \(M/K\).

For each weight the difference between its restriction
to \(\mathcal D\) and \(\rho\) times the unrestricted
weight has Fourier transform bounded by
\(O_A(X^d(\log X)^{-A})\) on the dual torus by
Lemma~\ref{lem:fourier90}. Each individual weight has
Fourier \(L^2\)-norm \(O(X^{d/2}\log X)\) by Parseval.
For three such weights \(U,V,W\) the sum of
\(U(Q)V(A)W(a_0 Q+d_0 A)\) is an integral over the dual
torus of the three Fourier transforms evaluated at
\(a_0^*\theta,d_0^*\theta,-\theta\), for the duals of the
multiplication maps. They preserve Haar measure since
both multiplications have full rank over \(\Q\).
Replacing one weight at a time, use the supremum bound
on the difference and Cauchy--Schwarz on the other two.
Consequently the restricted weighted triple count is
\(\rho^3\) times the original weighted count up to
\(o(X^{2d})\). The original count is \(\gg X^{2d}\) by
the application of \cite[Theorem~12.1]{Kai88} in
Section~\ref{sec:fields90}. Discarding coincident norms
costs \(O(X^{2d-1}\log^3 X)\) as before. This leaves
\(\gg X^{2d}/\log^3 X\) triples with distinct rational
prime norms, sufficient for the cube sieve. Each selected
Frobenius now gives \eqref{eq:blocks90} with the required
constancy on the entire block. The proof of
Theorem~\ref{th:fields90} goes through unchanged.

In Corollary~\ref{cor:orders90} the refinements for orders
only add fixed congruences at a given stage. In the
auxiliary prime steps restrict the Frobenius representatives
also to have image in \(\mathcal D\) on \(N\).
This extra test is in the same fixed Galois extension
used for the ray condition. The modified union of rational
conjugacy classes contains every prime of the new blocks
outside the fixed excluded set. For each compatible
refinement Chebotarev still gives the needed
\(\gg X^d/\log X\) auxiliary candidates, and the one-prime
exclusion and the uniform decision argument apply as stated.

Finally, for the natural action of \(S_d\) take \(L=K\)
and a \((d-1)\)-cycle fixing the distinguished letter.
It acts transitively on the other letters and belongs
to \(A_d\) when \(d\) is even. In the stated ranges the
stabiliser fixes just one letter, so its normaliser equals
itself and the automorphism group of \(K\) is trivial.
This proves all assertions.
\end{proof}

For \(S_4\), in the even coset of the point stabiliser
\(S_3\) the two three-cycles are admissible and the identity
is not. Thus \(\rho=2/3\), giving the factor \(8/27\) in the
weighted count. The element condition is still restrictive.
For the natural action of \(A_5\) a point stabiliser has
no element acting as a four-cycle on the remaining letters.
The argument does not give a rational support in that case
by this action, or eliminate the denominators in the cubic.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}